\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=0.98in]{geometry}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174B73}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={From one correspondence to all powers of a Mumford fourfold},
pdfauthor={J. Vincent Santini},pdfsubject={Tensor generation, integral Hodge classes and an odd-degree extension}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\OO}{\mathcal O}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\lie}{\mathfrak{sp}}
\newcommand{\sli}{\mathfrak{sl}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hg}{\operatorname{Hg}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\DD}{\mathcal D}
\newcommand{\CC}{\mathcal C}
\newcommand{\Alt}{\bigwedge}

\newcommand{\pt}{\mathsf t_2}
\newcommand{\R}{\mathbb R}
\newcommand{\fO}{\mathfrak O}
\newcommand{\fp}{\mathfrak p}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\sig}{\operatorname{sig}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[One correspondence and all powers]{From one correspondence to all powers\\ of a Mumford fourfold}
\author{J. Vincent Santini}
\date{29 December 2026. Preprint candidate based on version 10.2}
\subjclass[2020]{14C30, 14K05, 20G05, 11R16}
\keywords{Mumford fourfold, Hodge class, tensor invariant, integral lattice, partial transpose}
\makeatletter
\def\Small{\@setfontsize\Small{10}{12}}
\def\SMALL{\@setfontsize\SMALL{10}{12}}
\def\Tiny{\@setfontsize\Tiny{10}{12}}
\def\tiny{\@setfontsize\tiny{10}{12}}
\makeatother
\begin{document}
\begin{abstract}
For a Mumford fourfold with full Hodge group, results of Bhattacharjee,
Mandal and Bhattacharya imply that one algebraic exceptional class on
the square suffices for the rational Hodge conjecture on every power.
We count uses of its primitive trace-free part. With at most zero, one
or two uses, the polarization and this tensor generate spaces of
four-tensors of dimensions $3,5,8$. We compute the resulting symmetric
quartic. For a principal polarization we identify the integral quotient
by saturated divisor products with a quotient of a cubic order.
We also give a criterion for odd numbers of tensor factors.
An appendix proves, for the family of Bouchet, Hanselman, Pieper and
Schiavone, that this order lies in the order of index $28$ attached to the
prime above seven. A second, certificate-based argument proves equality
on the stated marked monodromy input, and gives explicit integral Betti
representatives attaining the minimum.
We do not construct the initial algebraic class. A recent
preprint of Zheng announces such classes for some of these families,
including the one in the appendix. We have not verified this claim.
\end{abstract}
\maketitle
\noindent\emph{Created with the help of my AI assistant. AI systems contributed substantially to
the arguments, computations and exposition; see ``Checks and disclosure.''}

\section{The question and the results}
Let $X$ be a complex abelian fourfold, $V=H^1(X,\Q)$ and $G=\Hg(X)$.
We assume that $G$ is semisimple, with simply connected cover the
restriction of scalars from a totally real cubic field $K$ of an inner
form of $\SL_2$. Abelian fourfolds of this kind were constructed by
Mumford \cite{Mumford}. Over a splitting field the representation is
\[
 V=U_1\otimes U_2\otimes U_3,\qquad \dim U_i=2,
\]
with one standard module for each embedding $\sigma_i$ of $K$.
We omit scalar extensions in split formulas. All tensor constructions
use ordinary permutations of vector spaces. Cohomology has rational
coefficients unless specified.

Write $\Hdg^p(Y)$ for the rational classes of type $(p,p)$ and
$\DD^2$ for the span of products of divisor classes on $X^2$.
Fix an ample divisor class $\theta$. For $\alpha\in\Hdg^2(X^2)$ put
\begin{equation}\label{defz}
 P=\ker(\theta^3\cup -:H^2(X)\to H^8(X)),\qquad
 z_\alpha(v)=(p_2)_*\bigl(p_1^*(v\theta^2)\,\alpha\bigr)\quad (v\in P).
\end{equation}
Here $p_i$ are the projections. We recall below why $z_\alpha$ belongs
to $\End_G(P)=K$ and why it is scalar exactly on $\DD^2$. Define
\begin{equation}\label{det}
 a=z_\alpha-\tfrac13\Tr z_\alpha,\qquad
 D(\alpha)=3\Tr(z_\alpha^2)-(\Tr z_\alpha)^2=3\Tr(a^2),
 \qquad\Tr=\Tr_{K/\Q}.
\end{equation}
Let $A$ act by $a$ on $P\subset\Alt^2 V\subset V^{\otimes2}$ and by
zero on the polarization line and $\Sym^2 V$.

Use the alternating form $b(v,w)=\int_X vw\theta^3$ to identify
an operator $L$ on $V^{\otimes2}$ with the form
\[
 t_L(v_1,v_2,v_3,v_4)=(b\otimes b)\bigl(L(v_1\otimes v_2),v_3\otimes v_4\bigr).
\]
Let $\CC_r$ be the rational span of four-tensors obtained from $b$, its
inverse and at most $r$ copies of $t_A$ by tensor product, permutation
and contraction. We use the same notation for the corresponding operators.

\begin{theorem}\label{main}
If $\alpha\notin\DD^2$, then
\[
 \dim\CC_0=3,\qquad\dim\CC_1=5,\qquad
 \CC_2=\End_G(V^{\otimes2}),\quad \dim\CC_2=8.
\]
Thus two occurrences are necessary and sufficient. If, in addition,
$\alpha$ is algebraic, every rational Hodge class on every power of
$X$ is algebraic.
\end{theorem}

The count concerns the specified tensor operations. It places no lower
bound on the degrees of geometric cycles. Section~\ref{sec:four} computes
the missing symmetric tensor explicitly. Section~\ref{sec:int} gives
an intersection test and proves that, for a principal polarization and
$K=\Q(\zeta_7+\zeta_7^{-1})$, every integral Hodge class satisfies
$D(\alpha)=224(m^2-mn+n^2)$ for some integers $m,n$. For the family of
\cite{BHPS}, Appendix~\ref{app:seven} proves that the multiplier order of the
primitive lattice lies in $\Z+2\mathfrak p^2$, with $\mathfrak p$ the prime above
seven; Corollary~\ref{necessary-spectrum} then makes every positive value
of $D$ equal to $1568$ times a norm from $\Z[\omega]$.
Section~\ref{sec:hyp} adds a cyclic-vector proof of equality on the
stated integral monodromy comparison, and Section~\ref{sec:witness}
gives integral middle tensors attaining the minimum. These are
cohomological statements, not constructions of algebraic cycles.

There is also a criterion in higher dimension. Replace the cubic field
by a totally real field of odd degree $d\ge3$, with the same full group
hypothesis and $V=\bigotimes_{i=1}^d U_i$. Now $g=\dim X=2^{d-1}$.
Set
\begin{equation}\label{wi}
 W_i=\Alt^2 U_i\otimes\bigotimes_{j\ne i}\Sym^2 U_j
 \ \subset\ \Alt^2 V.
\end{equation}

\begin{theorem}\label{odd}
In this odd-degree setting the rational Hodge conjecture on every power
of $X$ is equivalent to the existence of one rational algebraic class
$\alpha$ of codimension two on $X^2$ whose operator
\[
 v\longmapsto (p_2)_*\bigl(p_1^*(v\theta^{g-2})\,\alpha\bigr)
 \qquad(v\in H^2(X))
\]
has pairwise distinct scalars on the $W_i$. No separation from the
other summands is required.
\end{theorem}
The converse uses the rational Hodge conjecture on $X^2$ alone, so
in this setting the conjecture for the square is equivalent to that for all powers.

\subsection*{Previous work}
Hazama \cite{Hazama} showed that products of divisor classes do not
exhaust the Hodge classes on the square; Galluzzi \cite{Galluzzi} gives
a geometric description of these classes. Galluzzi's paper on Kuga--Satake
varieties \cite{GalluzziKS} had already decomposed $\Alt^2 V$ and $\Sym^2 V$ under
$\SL_2^3$ (Theorem~3.4 there), singled out the nine-dimensional K3-type
summand of $\Sym^2 V$ with endomorphism algebra $K$ (Lemma~4.5 and
Proposition~4.7) and shown that its Kuga--Satake variety is isogenous to
$X^{32}$ (Theorem~4.10). For fourfolds, the decomposition of $V^{\otimes2}$ in
Section~\ref{sec:square} is the one found there.
Moonen and Zarhin \cite[Theorem 0.1(iii)]{MZ} identify the exceptional
case on the square; for simple fourfolds the result is from their earlier
paper \cite{MZ95}. Bhattacharjee, Mandal and Bhattacharya
\cite[Proposition 21.2, Theorem 21.7 and Lemma 21.20]{BMB} give the
cubic description, prove the passage from both exceptional classes to
all powers and explain why one class gives the other. These numbers are
those of release v5.1.0, which its authors have since replaced; in
\cite{BHB} the statements are Proposition~3.2, Theorem~3.7 and
Lemma~3.20. The fourfold
implication in Theorem~\ref{main} is thus already available.
Their proof of Theorem 21.7 and Remark 21.8 use seven multilinear
directions from the full space on the square and a composite to reach
the eighth. We count occurrences of a single fixed trace-free input.

The square and the passage from algebraic data on the K3-type summand
of $\Sym^2 V$ to all powers are also treated in
\cite[Proposition 3.2]{LR1} and \cite[Theorem 1]{LR2}. In
Theorem~\ref{odd} we start on $\Alt^2 V$ and recover that symmetric
summand as the kernel of a commutator. Saller's note \cite{Saller} gives a
K3 criterion for all powers (Theorem~B) and, for
abelian varieties of Viehweg--Zuo type over compact quaternionic Shimura
curves, the equivalence of the Hodge conjecture for all powers with the
algebraicity of the Hodge classes of degree four on the square
(Theorem~4.8(c)). Saller's Remark~4.5 also describes the symmetric invariant
four-tensor, which comes from Cayley's hyperdeterminant, by the same values
$1,-3,0$ as the operator $H_4$ of Section~\ref{sec:four}, and explains that composites
of correspondences are needed to reach it. Compare the independent contractions
of standard modules in \cite[\S4]{CC}. A later public version is
Zheng \cite{Zheng}, whose record names an earlier version under the title
of \cite{CC}. Under the hypothesis that $K(i)$ or $K(\sqrt{-3})$ embeds in the
quaternion algebra, Zheng pairs the three planes independently on an
auxiliary abelian sixfold and obtains cycles $Z(\mu)$ on the square acting
by $\sigma_i(\mu)$ on the three summands of $P$
\cite[\S4 and Example~4.1]{Zheng}. Under the same hypothesis Zheng
announces the rational Hodge conjecture for all powers of every member of
the family \cite[Theorem~1.1]{Zheng}. By \cite[p.~3]{Zheng} this covers both
families of \cite{BHPS}, whose quaternion algebras ramify only at two real
places \cite[\S2.3]{BHPS}. If the announcement is correct, the algebraic class
assumed in Theorem~\ref{main} exists for those two families, by Zheng's work and
not by ours. Zheng also observes \cite[p.~27]{Zheng} that
products of the polarization span at most three of the eight invariant
four-tensors; this is the equality $\dim\CC_0=3$ of Theorem~\ref{main}.
Zheng refers as well to Bhattacharjee and Bhattacharya, who compare $X$ with an
abelian sixfold: if one generator of a line over $K$ of Hodge classes
linking the two is algebraic, so is every Hodge class on every power of
$X$ \cite[Theorem~7]{BB}. Their Theorem~14 shows that real multiplication on the
associated K3 surfaces is algebraic for the fields of conductors seven and
nine. We have not
verified Zheng's Proposition~2.1, on which these cycles rest, and we use no geometric existence claim from these
manuscripts. The question of providing the required cycle for a given $X$
is separate; for the explicit families it is raised in
\cite[\S5.1]{BHPS}, where explicit surfaces in the fourth power of the curve
are asked for.

A general form of the principle behind Theorem~\ref{main}, that contractions
of a tensor with closed orbit generate the invariants of its stabilizer,
with a bound on the number of copies linear in the length of the target, is
given by Pineda Montoya
\cite[Theorem~A]{Pineda}, who builds on Meir, Schrijver, Draisma and
Regts, and Derksen. The counts $3,5,8$ and the two uses of Theorem~\ref{main} are the
explicit case of a Mumford fourfold. Of that paper we have read the introduction
and the statement of that theorem only. Baldi, Binyamini, Daw and Urbanik
\cite[\S1.1]{BBDU} recall Mumford's fourfolds, their exceptional classes on
the square and the families of \cite{BHPS} among examples for which the
algebraicity of Hodge classes can be studied, and extend the endomorphism estimates of Masser and W\"ustholz to
integral Hodge tensors \cite[\S4]{BBDU}; Section~\ref{sec:int} computes one
lattice of such tensors exactly and uses nothing of theirs. Milne
\cite[\S2.3]{Milne} reports recent announcements of the Hodge conjecture
for abelian varieties with complex multiplication and records that this
case is not known to imply the conjecture for all abelian varieties.
The original papers are a preprint of OpenAI \cite[Theorem~1.1]{OpenAI} and one
of van Hoften and Sempliner \cite[Theorem~I]{vHS}, whose proof is a variant
of it. We have verified neither and use neither.
For all powers of fourfolds with complex multiplication the conjecture is
proved in a preprint of Li \cite[Theorem~1.3]{Li}.
Accordingly we infer nothing about $X^2$ from its fibres with complex
multiplication. Earlier work on the fibre used in Appendix~\ref{app:seven},
and on fibres of that kind, is credited at the end of \S\ref{oas:sec:fibre}.

\section{The square and its tensor operations}\label{sec:square}
On the split square $V^{\otimes2}$ let $F_i$ exchange just the two
copies of $U_i$, and let $F=\prod_i F_i$ be the full flip.
A choice of signs for the $F_i$ gives a tensor product of symmetric
and alternating squares. These are pairwise nonisomorphic irreducibles,
since precisely the factors with positive signs act nontrivially.
Each has multiplicity one. Galois acts on the signs by its permutation
of the embeddings. For three factors the negative eigenspace of $F$ is
\[
 \Alt^2 V=\Q\theta\oplus P,\qquad P_{\C}=\bigoplus_i W_i.
\]
Indeed the all-negative line is the unique invariant line and
$\int_X\theta^4\ne0$. The three pieces $W_i$ have dimension nine.
The algebra of equivariant functions on the three embeddings is $K$.
This gives $\End_G(P)=K$ even for a non-Galois cubic. The operator in
\eqref{defz} preserves $P$ since it is equivariant.

The dimensions eight and six of $\Hdg^2(X^2)$ and $\DD^2$, computed in the
next proof, are not new. Moonen's notes \cite[(5.9)]{Notes} list the dimensions
of the spaces of Hodge classes on $X^2$ in every degree, next to those for a
fourfold with full symplectic group.

\begin{lemma}\label{quotient}
The map $\alpha\mapsto z_\alpha\bmod\Q$ induces an isomorphism
$\Hdg^2(X^2)/\DD^2\simeq K/\Q$. In particular
$D(\alpha)=\sum_{i<j}(\sigma_i z_\alpha-\sigma_j z_\alpha)^2$
is positive precisely off $\DD^2$.
\end{lemma}
\begin{proof}
Hodge classes are the diagonal $G$-invariants in even degrees.
The signed action on the three matchings of four slots for one
standard module, modulo the alternating Pl\"ucker relation, has
character $(2,0,2,-1,0)$ on $1,(12),(12)(34),(123),(1234)$.
Indeed a fixed matching contributes a sign for each reversed pair,
and the relation affords the sign character. Cubing the character
and alternating separately in blocks of size $j$ and $4-j$ gives
\[
 \dim\bigl(\Alt^j V\otimes\Alt^{4-j}V\bigr)^G
   =1,1,4,1,1\qquad(j=0,\ldots,4).
\]
For $j=0,1,2$ the averages are $(8+3\cdot8-8)/24$, $(8-2)/6$ and
$(8+8)/4$. Hard Lefschetz identifies the middle component via
$\int_X uv\theta^2$ with $\End_G(H^2(X))=\Q\oplus K$.
The induced map to $K/\Q$ is onto.

Put $\theta_i=p_i^*\theta$ and $\xi=m^*\theta-\theta_1-\theta_2$
for addition $m$. These classes span the three invariant lines in
$H^2(X^2)$, one per bidegree. They are fixed by $\Sp(V,b)$, so their
products act by scalars on its irreducible primitive module $P$.
Four products $\theta_1^2,\theta_1\xi,\xi\theta_2,\theta_2^2$ have
distinct bidegrees and are nonzero by hard Lefschetz. In bidegree
$(2,2)$ the tensors $\theta_1\theta_2$ and $\xi^2$ have ranks one and
twenty-eight, since the latter is a nonzero multiple of the exterior
square of a perfect tensor. This gives the six-dimensional kernel.
The final assertion follows by expansion and total reality.
\end{proof}

\subsection{Realization of the operators}\label{sec:real}
We record conventions valid also for odd $d$. Put
$b(v,w)=\int_X vw\theta^{g-1}$. Identify tensors with the component
of multidegree $(1,\ldots,1)$ on a power of $X$. We call a tensor
algebraic if it belongs to the span of rational cycle classes there,
extending the span when we extend coefficients. Multiplication by $2$
on a single factor acts by $2^j$ in degree $j$. Interpolation thus
selects any multidegree by algebraic operations. This is Lieberman's
argument for K\"unneth components on an abelian variety; see
Kleiman \cite[2A11]{Kleiman}. A contraction by $b$
is realized by restriction to a diagonal, multiplication by
$\theta^{g-1}$ and integration over that copy. The inverse tensor is
proportional to $\xi$, since the invariant line is unique. Ordinary
permutations differ from the geometric ones by the sign on degree-one
slots. Consequently index changes, tensor products, compositions and
permutations preserve algebraicity in this sense.

To lift a class $\alpha$, keep its middle component $\beta$, pull back
by addition on each pair and retain degree one on each of the four
factors. On the two exterior squares this applies
$j(v\wedge w)=v\otimes w-w\otimes v$. Convert the first pair to
inputs using $b\otimes b$ in that order. The resulting map vanishes
on $\Sym^2 V$. On the primitive part of $H^2(X)$ the induced pairing is
\begin{equation}\label{scale}
 (b\otimes b)(ju,jv)=
 -\frac{2((g-1)!)^2 h}{(g-2)!}\int_X uv\theta^{g-2},
 \qquad h=\int_X\theta^g/g! .
\end{equation}
Both forms are symplectically invariant on the irreducible primitive
module. In a rational basis with $\theta=\sum x_i\wedge y_i$,
$b(x_i,y_j)=(g-1)!h\delta_{ij}$. Taking $u=x_1\wedge x_2$ and
$v=y_1\wedge y_2$ gives $2((g-1)!h)^2$ on the left and
$\int_X uv\theta^{g-2}=-(g-2)!h$.

The projector $P_0$ onto the polarization line is algebraic by
contraction and insertion of the inverse tensor, normalized to fix that
line. Hence $\Pi=(I-F)/2-P_0$ selects the primitive module. Projecting
on both sides and dividing by the scalar in \eqref{scale} gives its
correspondence action, extended by zero. In dimension four subtract
$(\Tr z_\alpha/3)\Pi$ to obtain $A$. Thus $A$ is algebraic whenever
$\alpha$ is.

\section{Four tensor positions}\label{sec:four}
Throughout this section let $d=3$ and $\alpha\notin\DD^2$, so $a\ne0$.
Write $P_i$ for the projector onto $W_i$, $Q_i$ for the
projector onto the sign pattern positive only at $i$, and $E$ for
the all-positive projector. Thus $A=\sum_i a_iP_i$ with
$a_i=\sigma_i(a)$ and $\sum a_i=0$. The $P_i,Q_i$ are used over
a splitting field. Let $L^{\pt}$ be the partial transpose in the second
position with respect to $b$, defined by
$(M\otimes N)^{\pt}=M\otimes N^\dagger$ for the $b$-adjoint $\dagger$.

\begin{lemma}\label{linear}
For $B=\tfrac43(A^{\pt}-A)$ one has
\begin{equation}\label{B}
 B=\sum_i a_i F_i,\qquad FA=-A,\qquad FB=B+4A,\qquad B^{\pt}=-B .
\end{equation}
\end{lemma}
\begin{proof}
The form $b$ is proportional to the product of the three alternating
forms by invariance. On a two-dimensional factor the adjoint is
$N^\dagger=\tr(N)I-N$. Applying this to the second matrix unit in the
exchange $\sum E_{uv}\otimes E_{vu}$ sends that exchange to its
complement $I-F_i$. On tensor products over distinct labels this
calculation factors. We need no multiplicativity of partial transpose
under general composition.

For distinct $i,j,k$, expansion of
$8P_i=(I-F_i)(I+F_j)(I+F_k)$ gives
\[
 4(P_i-P_j)=(F_j-F_i)(I+F_k),\qquad
 4(P_i-P_j)^{\pt}=(F_i-F_j)(2I-F_k).
\]
Subtracting and using $\sum a_i=0$ gives the first identity in \eqref{B}. The last follows by transposition. The other two follow from
the scalar table, in which $P_0$ denotes the all-negative line.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Subspace & Dimension & $F$ & $A$ & $B$\\
\midrule
$\im P_0$ & 1 & $-1$ & 0 & 0\\
$\im P_i$ & 9 & $-1$ & $a_i$ & $-2a_i$\\
$\im Q_i$ & 3 & $1$ & 0 & $2a_i$\\
$\im E$   & 27 & $1$ & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
\end{proof}

\subsection{The number of occurrences}
With no input the three pairings span $\CC_0$, with independent
operators $I,F,P_0$. In a contraction using $t_A$ once, simplify chains
of pairings and inverse pairings. A closed chain contributes a scalar.
If two legs of $t_A$ are joined, what remains of it is a scalar or
an invariant two-tensor, hence gives only pairings. Otherwise the result
is a permutation of $t_A$, up to scalar. This also covers reversing a
pairing, which only changes a sign.

The permutations $(12),(34),(24)$ of the four arguments of $t_L$
act on operators by $LF,FL,-L^{\pt}$, respectively. The minus sign
comes from the alternating second pairing. These transpositions generate
the symmetric group. By Lemma~\ref{linear} the orbit of $t_A$ spans
exactly the two directions $A,B$. Indeed $a_i$ are distinct since
$a\ne0$ is trace-free in a cubic field. Restricting first to $\Sym^2 V$
and then to $P$ shows that $A,B$ are independent modulo $\CC_0$.

Put $s=\sum a_i^2$ and $c_i=a_i^2-s/3$. The operators
\[
 A_c=A^2-(s/3)\Pi,\qquad B_c=\tfrac43(A_c^{\pt}-A_c)
\]
have the same table with $a_i$ replaced by $c_i$. The eight operators
\begin{equation}\label{basis}
 I,\ F,\ P_0,\ A,\ B,\ A_c,\ B_c,\ B^2
\end{equation}
belong to $\CC_2$. To see independence, compare the average on the
three $Q_i$ with the value on $E$. This difference vanishes on the first
seven and is $4s/3>0$ on $B^2$. On the $Q_i$ the vectors
$(1)_i,(a_i)_i,(c_i)_i$ are independent by the Vandermonde determinant.
This eliminates $B,B_c$ from a relation. On the $P_i$ the same argument
eliminates $A,A_c$, leaving the three independent pairings. The eight
sign summands give the upper bound eight. This proves the dimension
assertions of Theorem~\ref{main}.

\subsection{The symmetric quartic}
Write $\mathcal S_4$ for the average over all ordinary permutations of
the arguments of $t_L$, transported back to operators. Put
$S=(I+F)/2$ and $H_4=E-3\sum Q_i$. This fixes a scale for the
symmetric invariant line. Its dimension is one by averaging the cubed
character in Lemma~\ref{quotient} without signs.

\begin{proposition}\label{quartic}
One has $\mathcal S_4(B^2)=-D(\alpha)H_4/9$.
\end{proposition}
\begin{proof}
Each $Q_i$ is self-adjoint for $b\otimes b$ and supported on $\Sym^2 V$.
Its form is therefore fixed by $(12),(34),(13)(24)$. Averaging over
the three pair partitions gives
\[
 \mathcal S_4(Q_i)=\tfrac13\bigl(Q_i-Q_i^{\pt}-FQ_i^{\pt}\bigr).
\]
The product formula for the sign projector gives
$8Q_i^{\pt}=(2I-F_i)F_jF_k=F(2F_i-I)$.
Thus the average is $\bigl(Q_i-S(2F_i-I)/4\bigr)/3$, with value
$-1/12$ on $E$, $1/4$ on each $Q_j$ and zero on the alternating
square. This is $-H_4/12$. The alternating inputs of $B^2$ vanish
under symmetrization, and $SB^2=4\sum_i a_i^2Q_i$. Use $D=3s$.
\end{proof}

\begin{remark}
The operator $B+P_0$ alone generates the rational commutant as an
algebra. Its eight eigenvalues are $0,1,\pm2a_i$. No $a_i$ is rational,
and $a_i=-a_j$ for distinct indices would force the third conjugate to
vanish. Interpolation over a splitting field and comparison of dimensions
give the assertion. The basis \eqref{basis} gives the stronger bound on
the number of occurrences.
\end{remark}

\section{Passage to powers and the odd-degree case}\label{sec:odd}
\begin{lemma}\label{powers}
If every individual $F_i$ is algebraic after scalar extension, the rational
Hodge conjecture holds on all powers of $X$.
\end{lemma}
\begin{proof}
For a standard plane $U$ the $\SL_2$-invariants in $U^{\otimes 2m}$
are spanned by pairings. This is the first main theorem for the
unimodular group \cite[Chapter~II, \S6, Theorem~2.6.A]{Weyl}; we include the count.
Indeed their dimension is the weight-zero
multiplicity minus the weight-two multiplicity,
$\binom{2m}m-\binom{2m}{m-1}$, by the weights of the irreducibles.
This counts noncrossing matchings by the reflection principle. The
corresponding tensors are independent. Order a basis $u>v$ and put
$u\otimes v-v\otimes u$ on each pair in increasing slot order.
The leading word marks the opening positions by $u$, and these recover
a noncrossing matching uniquely.

For $V$ the invariants are spanned by independent choices of one
matching for each label. The divisor tensor $\xi^{\otimes m}$ starts
with the same matching for every label. Applying $F_i$ in any two
positions permutes that label alone. This realizes every such choice
algebraically. The odd tensor powers have no invariants by a central sign.

For each multidegree on $X^n$ group the positions and take the exterior
quotient in each group. Normalized antisymmetrization is an equivariant
section, so the quotient is surjective on invariants. The maps are cup
products along diagonals, which preserve algebraicity. The rational span
of cycle classes is contained in the rational Hodge space, and the two
become equal after scalar extension. They were therefore equal over $\Q$.
\end{proof}
If $\alpha$ is algebraic in Theorem~\ref{main}, the operators
\eqref{basis} are algebraic by \S\ref{sec:real}. Their extended span
contains the $F_i$. Lemma~\ref{powers} finishes the proof.

\subsection{Isolating the Lie algebra}
For odd $d$ write $E_J$ for the joint projector with positive signs
exactly on $J\subseteq\{1,\ldots,d\}$. Write $P_i$ for the projector
onto $W_i$, with just one negative sign. Define $T=\bigoplus_i\im
E_{\{i\}}$. Identifying $\End(V)$ with $V\otimes V$ via $b$ and
suppressing Tate twists, the symplectic Lie algebra $\lie(V,b)$
corresponds to $\Sym^2 V$. Under conjugation its split decomposition is
\begin{equation}\label{sp}
 \lie(V,b)=\bigoplus_{|J|\ {\rm odd}} \mathfrak l_J,\qquad
 \mathfrak l_J=\bigotimes_{j\in J}\sli(U_j)\otimes
       \bigotimes_{j\notin J}\C I_j .
\end{equation}
Indeed the adjoint is negative on traceless plane endomorphisms and
positive on the scalars. Under the identification, $\mathfrak l_J$ corresponds
to $\im E_J$.

\begin{lemma}\label{commut}
Let $M$ be a rational $G$-equivariant operator on $V^{\otimes 2}$
with distinct eigenvalues $\lambda_i$ on $W_i$. The kernel of
\[
 \Phi:\lie(V,b)\longrightarrow\End(V^{\otimes 2}),\qquad
 Y\longmapsto [Y\otimes I+I\otimes Y,M]
\]
is the sum of the singleton terms in \eqref{sp}. If $M$ is algebraic,
the projector onto $T$ extended by zero is algebraic.
\end{lemma}
\begin{proof}
The singletons act by the Lie algebra of $G$, so they lie in the kernel.
For $|J|\ge3$ choose distinct $i,j\in J$. In standard bases $u,v$ take
$Y$ with $\operatorname{diag}(1,-1)$ on every label of $J$ and the
identity elsewhere. It belongs to $\mathfrak l_J$. In $W_i$ take the vector with
$u\otimes v-v\otimes u$ at $i$, $u\otimes v+v\otimes u$ at $j$,
and $u\otimes u$ elsewhere. Acting by $Y\otimes I$ interchanges
the alternating and symmetric types at $i,j$. The action of $I\otimes Y$
gives the same result since the two sign changes cancel. Hence the
commutator sends this vector to $2(\lambda_i-\lambda_j)$ times the
corresponding vector in $W_j$. Since $M$ is equivariant, so is $\Phi$.
Its kernel is a submodule of (\ref{sp}); by multiplicity one it is a sum
of the terms $\mathfrak l_J$, and every $|J|\ge3$ has been excluded.

Use the trace pairings $\tr(XY)$ on source and target to form $\Phi^*$.
The trace pairing restricts nondegenerately to $\lie(V,b)$, with
orthogonal projection $Y\mapsto(Y-Y^\dagger)/2$. These pairings,
their inverses and the projection use only evaluation, insertion of
the identity and the polarization. Thus forming $\Phi^*\Phi$ preserves
algebraicity. It is scalar on each $\mathfrak l_J$.

We check that this scalar is nonzero for each nonsingleton. All
eigenvalues of $M$ are real. Complex conjugation fixes every embedding
of the totally real field and hence every projector $E_J$, on which
the rational $M$ acts by a scalar. In the basis of $V_{\C}\otimes V_{\C}$ formed by products of the $u,v$,
each exchange is a real symmetric permutation matrix. Hence each $E_J$,
and $M$ with its real scalars, is real symmetric in this basis.
No real form of the $U_i$ is used; the traces are basis-independent. The chosen $Y$ is diagonal and real in
this basis. Thus $\Phi(Y)$ is real skew-symmetric and nonzero, so
\[
 \tr\bigl(Y(\Phi^*\Phi)(Y)\bigr)
   =\tr\bigl(\Phi(Y)^2\bigr)=-\sum_{r,s}\Phi(Y)_{rs}^2<0 .
\]
No definiteness of the trace pairing on the whole Lie algebra is needed.
The operator is semisimple by \eqref{sp}. Its zero projector is a
rational polynomial in it, obtained by dividing its minimal polynomial
by the variable and normalizing the value at zero to one. Transport
this projector to $\Sym^2 V$ and precompose with $S$. This gives the
claimed algebraic projector $\pi_T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}]
Given $\alpha$, use \S\ref{sec:real} to get $M$ with the prescribed
scalars on the $W_i$. These spaces are primitive because each has a
nontrivial group action. Lemma~\ref{commut} supplies $\pi_T$. The
partial transpose computation now gives
\[
 2^d\pi_T^{\pt}=\sum_i(2I-F_i)\prod_{j\ne i}F_j
      = F\left(2\sum_i F_i-dI\right).
\]
Consequently $\sum_iF_i$ is algebraic. Its eigenvalue $d-2$ isolates
exactly $\bigoplus W_i$, regardless of collisions of $M$ elsewhere.
On that sum interpolate $M$ at the distinct $\lambda_i$ to recover
each $P_i$ after extension of coefficients. Finally
\[
 2^dP_i^{\pt}=F_i\prod_{j\ne i}(2I-F_j).
\]
On a sign summand the eigenvalue is $\pm3^r$, $0\le r<d$, with the
sign of $F_i$. A rational polynomial taking $\pm3^r$ to $\pm1$ recovers
$F_i$. Lemma~\ref{powers} applies.

Conversely take a primitive element $x$ of $K$. The equivariant
operator $\sum_i\sigma_i(x)P_i$ descends to $\Q$ by the permutation of
the labels. On $\Alt^2 V$ it corresponds by hard Lefschetz to a rational
Hodge class in $H^2(X)\otimes H^2(X)$. The conjecture on $X^2$ makes
this class algebraic and the conjugates are distinct.
\end{proof}

\section{Intersections and integral classes on the fourfold}\label{sec:int}
Return to $d=3$. Write $\beta$ for the $H^2\otimes H^2$ component of
$\alpha$, $\Delta:X\to X^2$ for the diagonal and $v=\int_X\theta^4$.
The detector can be evaluated without choosing the cubic embeddings.
Put
\[
 c_0=\frac1v\int_{X^2}\alpha\theta_1^3\theta_2^3,\qquad
 l=\int_X\Delta^*\beta\,\theta^2,\qquad q=\int_{X^2}\beta^2\theta_1^2\theta_2^2 .
\]
Then
\begin{equation}\label{intersection}
 81D(\alpha)=27(q-c_0^2)-(l-c_0)^2 .
\end{equation}
Indeed the action of $\beta$ for the pairing $\int_X uv\theta^2$ on
$H^2(X)$ is $(c_0,z_\alpha)$ on $\Q\theta\oplus P$. It is self-adjoint,
since the distinct irreducibles are self-dual and orthogonal. Contracting
once gives its trace $l=c_0+9\Tr z_\alpha$. Contracting twice gives
the trace of its square $q=c_0^2+9\Tr(z_\alpha^2)$. Substitution proves
\eqref{intersection}. To obtain $\beta$ take the even part under
$(-1,1)$ on $X^2$ and subtract the pullbacks of its two restrictions
to the coordinate copies of $X$.

\subsection{The lattice quotient}
Assume henceforth that $\theta$ is a principal polarization. Put
$\Lambda=H^2(X,\Z)$, $P_\Z=P\cap\Lambda$ and
\[
 R=\{x\in K:xP_\Z\subseteq P_\Z\},\quad
 \mathcal L=\Hdg^2(X^2)\cap H^4(X^2,\Z),\quad
 \DD_{\rm sat}=\DD^2\cap\mathcal L .
\]
The multiplier ring $R$ is an order. Its elements are integral by
Cayley--Hamilton and a common denominator clears a rational basis of $K$.
Let $\DD_\Z$ be the additive span of products of integral divisors.

\begin{theorem}\label{integral}
The map $\alpha\mapsto z_\alpha/2\bmod\Z$ induces an isomorphism
$\mathcal L/\DD_{\rm sat}\simeq R/\Z$. Moreover,
$\DD_{\rm sat}/\DD_\Z\simeq(\Z/2\Z)^3$.
Both statements concern integral cohomology classes.
\end{theorem}
\begin{proof}
Use the integral pairing
$B_\Lambda(u,w)=\int_X uw\theta^2/2$. The divided power is integral by
expanding $\theta=\sum_{i=1}^4 x_i\wedge y_i$ in an integral symplectic
basis. An integral middle tensor defines an integral operator $T_\alpha$ for
this pairing. For a Hodge tensor its two coordinates are $(c,x)$ with
$c=c_0/2\in\Z$ and $x=z_\alpha/2\in R$. The splitting into K\"unneth
components is integral since the cohomology is torsion-free.

Put $e_i=x_i\wedge y_i$. On their span the Gram matrix is the all-ones
matrix minus the identity. The other basis elements pair in unimodular
blocks coming from pairs of distinct indices. They are orthogonal to
the $e_i$. In particular $|\det B_\Lambda|=3$ and $B_\Lambda(\theta,\theta)=12$.
In the first block $P_\Z$ is the sum-zero lattice with the negative dot
product. Thus
\[
 P_\Z^\vee/P_\Z\simeq\Z/4\Z,\qquad
 w=e_1-\theta/4\quad\text{generates this quotient}.
\]
Indeed the basis $e_i-e_4$ for $1\le i\le3$ has Gram determinant of
absolute value four, and $w$ has order four modulo the lattice. The dual
here is for $B_\Lambda$ in $P$. The lattice $\Lambda$ is obtained from
$\Z\theta\oplus P_\Z$ by adjoining $e_1=\theta/4+w$.

Every $x\in R$ is self-adjoint, so it preserves the dual and induces
multiplication by some $r_x\bmod 4$ on its cyclic quotient. Choose
$c\equiv r_x\bmod4$ with $3\mid c$. Then $(c,x)$ preserves $\Lambda$ by the
description of $e_1$. At $2$ the pairing on $\Lambda$ is unimodular, so this
operator comes from an integral tensor locally. At odd primes the
lattice splits as the line and the primitive part. The latter is
unimodular and the line requires $c/12$ to be integral locally, which
holds. Hence the rational tensor is integral everywhere and is a Hodge
class by equivariance. This proves surjectivity. The kernel description
follows from Lemma~\ref{quotient} and $R\cap\Q=\Z$.

For scalar $x=n\in\Z$ the same conditions $c\equiv n\bmod4$, $3\mid c$
are necessary and sufficient. The corresponding integer pairs have
basis $(12,0),(-3,1)$. These come from $\theta_1\theta_2$ and $\xi^2/2$.
Indeed $\xi=\sum_i(x_i\otimes y_i-y_i\otimes x_i)$ and the component
of $\xi^2/2$ on the $e_i$ is $-\sum_i e_i\otimes e_i$. This gives
$-3$ on the line and $1$ on the sum-zero subspace, hence $1$ on all
of $P$ by symplectic invariance.

In the four remaining bidegrees the primitive generators are
$\theta_1^2/2,\theta_1\xi,\xi\theta_2,\theta_2^2/2$. Each is integral
with a coefficient $\pm1$ in the exterior basis. Likewise
$\theta_1,\xi,\theta_2$ generate the integral divisor classes by their
bidegrees, primitivity and the Lefschetz $(1,1)$ theorem. Their products
double exactly the three divided squares in the displayed bases.
\end{proof}

\begin{corollary}\label{seven}
Let $K=\Q(u)$ with $u=\zeta_7+\zeta_7^{-1}$. For every $\alpha\in\mathcal L$
there are $m,n\in\Z$ with
\begin{equation}\label{224}
             D(\alpha)=224(m^2-mn+n^2).
\end{equation}
In particular a positive value is at least $224$.
\end{corollary}
\begin{proof}
In the notation of Theorem~\ref{integral}, the restriction of $T_\alpha$ to
$P$ has scalar $x$ in $K$. Let $f$ be the minimal polynomial of $x$.
Then $f(T_\alpha)=f(c)\pi_\theta$, where the rational projector $\pi_\theta$
onto the line sends each $e_i$ to $\theta/4$ and kills the other basis
elements. Its exact denominator is four, so $4\mid f(c)$.

Here $\OO_K=\Z[u]$. For instance, the real elements of
$\Z[\zeta_7]$ are generated additively by $1$ and
$\zeta_7^j+\zeta_7^{-j}$, $1\le j\le3$, by comparing coefficients
modulo $1+\cdots+\zeta_7^6=0$. The polynomial $t^3+t^2-2t-1$ of $u$
has no root modulo two, so $2$ is inert. If $x\notin\Q$, then
$f(c)=N_{K/\Q}(c-x)$ is even, forcing $x-c\in2\OO_K$.
For $x\in\Q$ the same congruence is immediate. Thus
$x=c+2(k+mu+nu^2)$ for integers $k,m,n$.
The traces of $u,u^2,u^3,u^4$ are $-1,5,-4,13$.
Substitution of $z_\alpha=2x$ in \eqref{det} gives \eqref{224}.
\end{proof}
We have shown $R\subseteq\Z+2\OO_K$ in this case. Equality, attainment
of the bound and algebraic realization do not follow from the calculation.
The universal line-gluing argument imposes no further condition at seven
on an element already preserving the actual primitive lattice; it does not
show that the actual multiplier order is locally maximal there.
A rational cycle with cleared denominator $N$ is tested by applying
\eqref{224} to its integral multiple, with $D$ scaled by $N^2$.

\subsection{Using the intersection test}
For $\alpha=\xi^2/2$ one has $(c_0,z_\alpha)=(-6,2)$. Thus
$l=-6+54=48$ and $q=36+108=144$. Formula~\eqref{intersection} gives
$27(144-36)-(48+6)^2=0$, as it must for a divided divisor square.
In contrast, the formal choice $z_\alpha=2u$ gives $D=56$ and is
excluded for an integral class. Even divisibility by $224$ is only a
first test. The value $448$ is excluded because
$m^2-mn+n^2\equiv(m+n)^2\bmod 3$ cannot equal $2$ modulo three.

A second test uses the three values of $D$ on two proposed classes
and their sum. It can certify generation of the integral quotient
without first computing the multiplier ring.

\begin{corollary}\label{index}
Under the hypotheses of Corollary~\ref{seven}, put $R_*=\Z+2\OO_K$.
Let $\alpha_1,\alpha_2\in\mathcal L$ be independent modulo $\DD^2$.
Write $D_i=D(\alpha_i)$, $C=D(\alpha_1+\alpha_2)-D_1-D_2$ and
$N=[\mathcal L:\DD_{\rm sat}+\Z\alpha_1+\Z\alpha_2]$. Then
\begin{equation}\label{indexform}
 4D_1D_2-C^2=3\cdot224^2\, [R_*:R]^2 N^2 .
\end{equation}
If the left side equals $3\cdot224^2$, the two classes form a basis
modulo $\DD_{\rm sat}$ and $R=R_*$.
\end{corollary}
\begin{proof}
Write the coordinates of $z_{\alpha_i}/2$ modulo $\Z$ in the basis
$2u,2u^2$ of $R_*/\Z$ as columns of a matrix $U$. By
Theorem~\ref{integral}, $|\det U|=[R_*:R]N$. Formula~\eqref{224}
identifies the matrix with diagonal $2D_1,2D_2$ and off-diagonal $C$
with
\[
 224\,U^{\mathsf t}\begin{pmatrix}2&-1\\-1&2\end{pmatrix}U .
\]
Taking determinants gives \eqref{indexform}.
\end{proof}
For example, three values all equal to $224$ would suffice.
For a larger determinant the test alone need not distinguish the two
indices. These statements concern proposed integral classes and supply
no such pair.

\subsection{A necessary spectrum and attainment at conductor seven}\label{sec:spectrum}
Keep $K=\Q(u)$, $u=\zeta_7+\zeta_7^{-1}$, as in Corollary~\ref{seven}.
Let $\mathfrak p=(u-2)$ and put
\[
 R_0=\Z+2\mathfrak p^2 .
\]
The first statement below is a necessity result for orders inside $R_0$.
The second requires equality. Neither constructs an algebraic class.

\begin{corollary}[Necessary spectrum]\label{necessary-spectrum}
Under the hypotheses of Corollary~\ref{seven}, assume $R\subseteq R_0$.
Then every positive value of $D$ on $\mathcal L$ is $1568N$, where $N$ is a
positive integer in which each prime congruent to $2$ modulo $3$ occurs
to even exponent. In particular a positive value is at least $1568$.
\end{corollary}
\begin{proof}
We first show
\[
 R_0=\Z+14\Z u+\Z(6u+2u^2).
\]
The element $u-2$ is a root of the Eisenstein polynomial
$t^3+7t^2+14t+7$, so $\mathfrak p$ is prime with $\mathfrak p^3=(7)$,
and $2$ is inert. The image of $\Z$ has index $4$ in $\OO_K/2\OO_K$ and
index $7$ in $\OO_K/\mathfrak p^2$. Hence $R_0$ has index $28$ in $\OO_K$.
The order on the right also has index $28$, and it lies in $R_0$ since
$14u=14(u-2)+28$ and $6u+2u^2=2(u-2)^2+14(u-2)+20$, where
$14(u-2)\in2\mathfrak p^4$.

By Theorem~\ref{integral}, $x=z_\alpha/2$ lies in $R\subseteq R_0$, so
$x\equiv14a u+(6u+2u^2)b\bmod\Z$ for integers $a,b$.
Thus in \eqref{224} we have $m=7a+3b,n=b$. Direct expansion gives
\[
 (7a+3b)^2-(7a+3b)b+b^2
 =7(b^2+5ab+7a^2)=7((b+3a)^2-(b+3a)a+a^2),
\]
so $D(\alpha)=1568\bigl((b+3a)^2-(b+3a)a+a^2\bigr)$.
The form on the right is the norm on the Eisenstein integers
$\Z[\omega]$, $\omega^2+\omega+1=0$. This ring is Euclidean for the
norm: rounding the two real coordinates in the basis $1,\omega$
gives a remainder of norm at most $3/4$ of the divisor norm. The prime
$3$ ramifies, primes $p\equiv1\bmod3$ split, and primes
$p\equiv2\bmod3$ are inert (reduce $\omega^2+\omega+1$ modulo $p$).
Since the ring is principal, a split prime has a factor of norm $p$;
inert primes have norm $p^2$, and the ramified prime has a factor of norm
$3$. Unique factorization and multiplicativity prove the stated
criterion. This is classical arithmetic, not a new norm theorem.
Inclusion alone gives no attainment.
\end{proof}

\begin{corollary}[Attainment]\label{actual-spectrum}
If in addition $R=R_0$, every value $1568N$ of
Corollary~\ref{necessary-spectrum} occurs on integral Hodge classes.
The minimum $1568$ is attained by integral Hodge classes, not
necessarily algebraic classes. There is a basis of
$\mathcal L/\DD_{\rm sat}$ whose two elements and sum have this value.
\end{corollary}
\begin{proof}
The change $(a,b)\mapsto(b+3a,a)$ has determinant $-1$, hence is
unimodular, so every norm occurs for some pair $(a,b)$.
Surjectivity in Theorem~\ref{integral} realizes each pair by an
integral Hodge class. It does not realize it by algebraic cycles.
The coordinate pairs $(a,b)=(0,1),(1,-3)$ form a unimodular basis.
They and their sum give $D=1568$. Their discriminant test has
$C=-1568$ and $4D_1D_2-C^2=3\cdot1568^2=7375872$.
\end{proof}
Even a value such as $1568\cdot10$ is excluded, although its quotient
by $1568$ is $1$ modulo $3$; both inert prime factors have odd exponent.
The value $224$, allowed by the universal screen of
Corollary~\ref{seven}, is excluded as soon as $R\subseteq R_0$.
For a rational algebraic cycle one must first clear its denominators;
neither integral saturation nor this arithmetic certifies effectivity or
a nonzero detector on an algebraic cycle.

\subsection{Two routes to the conductor-seven order}\label{sec:hyp}
Consider the family of Jacobians of Bouchet, Hanselman, Pieper and
Schiavone \cite{BHPS}, with the principal polarization. We retain two
proofs with different roles. Appendix~\ref{app:seven} proves the
inclusion $R\subseteq R_0$ from the Mumford-type hypothesis
\textup{(H1)} and a specialization at $t=1$, without computing
monodromy. The equality below uses \textup{(H1)} and a stated
integral monodromy comparison for the explicit equation
\eqref{oas:family}. Thus the necessity result is independent of that
comparison. Neither route requires an algebraic exceptional class.

First make the flatness assertion precise. Over the universal cover
of the smooth parameter curve, mark the rational primitive local
system $P$ and its saturated integral lattice $P_\Z$. For any
rational endomorphism of $P$ the locus on which it preserves the
Hodge filtration is closed analytic. A rational endomorphism
preserving the filtration is a Hodge endomorphism. Outside the
countable union of the proper such loci (and their deck translates),
rational Hodge endomorphisms therefore remain Hodge everywhere on
the cover. Write $K$ for the resulting three-dimensional field
under \textup{(H1)}. Deck transformations normalize $K$; it is not
necessary to assume at this point that they centralize it. At any
fibre with full Hodge group the endomorphism field has dimension
three and contains this transported field, so the two agree. The
multiplier order is consequently the same, up to the induced
field identification, at all such fibres. No assertion that the
marking point $t=2$ itself has full Hodge group is used.

\begin{lemma}[Cyclic-vector certificate]\label{cyclic-order}
In the genus-four integral arc marking described below, let $A,B$
be the primitive exterior-square matrices of the meridians about
$t=0,1$. On \textup{(H1)} and the stated comparison of those
matrices with the integral local system of \eqref{oas:family},
\[
 R=\Z+2\fp^2=\Z+14\Z u+\Z(6u+2u^2),
 \qquad u^3+u^2-2u-1=0.
\]
\end{lemma}
\begin{proof}
The exact word calculation gives $A^2=B^7=I$. Conjugation by either
matrix on $K$ is an automorphism of a cubic field; its order divides
$3$ and also divides $2$ or $7$, respectively. Thus $A,B$ centralize
$K$. This argument uses only the two specified loops and not a
claim that the full fundamental group acts trivially.

Put $S=\sum_{i=0}^6 B^i$. In the saturated primitive basis specified
below, the first three independent columns of $S$ form a basis of
$U=\ker(B-I)$. The restriction of $SA$ to $U$ has matrix
\[
 C=\begin{pmatrix}-2&-1&-5\\-6&-5&2\\1&1&0\end{pmatrix},
 \qquad \det(TI-C)=T^3+7T^2+7T-7.
\]
Take $v$ to be the first of these columns. Starting with $v$,
process retained columns in order, testing $A$ and then $B$ on
each. Retain a column whenever it increases rational rank.
The certified word calculation gives $27$ columns $g_i v$ and,
in that order, a matrix $D_v$ with
\[
 \det D_v=97\,531\,671\,337\,469\,214\,720
         =2^{26}\cdot3\cdot5\cdot7^{13}.
\]
Evaluation at $v$ injects the rational joint commutant of $A,B$
into $U$: an operator in the kernel annihilates all $g_iv$.
The commutant contains $K$ of dimension three, while $U$ has
dimension three. Hence it is precisely $K$, and evaluation
at $v$ is bijective onto $U$.

Let $X_0$ be the unique operator in $K$ with $X_0v=SAv$. Its
matrix, without using a large commutant solve, is
\[
 X_0=[\,g_iSAv\,]_{i=1}^{27}D_v^{-1}.
\]
As $U=Kv$ and $SA$ commutes with $K$, $X_0$ and $SA$ agree on $U$.
The displayed cubic annihilates $X_0$ by evaluation. Put
$u=-(X_0+3I)/2$. Substitution gives the irreducible polynomial
$u^3+u^2-2u-1=0$. The following integral matrices are obtained from
the word calculation:
\[
 Y=14u,\qquad Z=6u+2u^2.
\]
Their largest absolute entries are $32$ and $15$. Selecting, in
each matrix, the first-row entries in columns $1,4,9$ gives the
following three evaluation rows on the ordered basis $(I,Y,Z)$:
\[
 \begin{pmatrix}1&-1&2\\0&-11&-4\\0&14&5\end{pmatrix}.
\]
Its determinant is $1$. Thus an operator in their rational span
is integral if and only if its coefficients in this basis are
integers. Since $I,Y,Z$ span $K$, this gives exactly the order
of index $28$ computed arithmetically in the proof of
Corollary~\ref{necessary-spectrum}. The order is Galois-stable, so
this conclusion is independent of the choice of the cubic conjugate
of $u$. The exact monodromy and lattice checks supporting the
numerical entries above are specified next.
\end{proof}

\paragraph{Integral comparison and reproducibility.}
Here is the geometric meaning of the retained integer certificate
and the precise input to Lemma~\ref{cyclic-order}. Multiply the
right side of \eqref{oas:family} by $64$ (rescaling the ordinate
by $8$). At the reference point $t=2$, label the ten branch
points by the real coordinate after multiplication by $10000+3244i$.
The certificate follows the two based meridians of $0,1$ in the
$t$-plane, with vertices (in units of $1/20$)
\[
\begin{split}
 &(40,0),(40,10),(-10,10),(-10,-10),\\
 &\hspace{12mm}(10,-10),(10,5),(40,5),(40,0);\\
 &(40,0),(40,10),(10,10),(10,-10),\\
 &\hspace{12mm}(27,-10),(27,5),(40,5),(40,0).
\end{split}
\]
These paths have only the indicated puncture in their respective
interiors; the leading-coefficient drop at $27/16$ is excluded.
The third (control) loop surrounds that drop, a smooth point of
the binary model.

For completeness, the acceptance criterion for the finite root
certificate is as follows. In numerator units with denominator
$20\cdot2^{37}$, expand the scaled polynomial at a segment start
and a proposed root centre as $\sum c_{ij}W^iZ^j$ in Gaussian
integer coefficients (after clearing denominators). If the
segment length is $h$ and the root-disc radius is $r$, verify
\[
 r\max(|\Re c_{01}|,|\Im c_{01}|)
 >
 \sum_{(i,j)\ne(0,1)} (|\Re c_{ij}|+|\Im c_{ij}|)h^i r^j.
\]
Rouch\'e's theorem gives exactly one simple root in each of
ten pairwise disjoint discs throughout the segment. At all vertices
the separate radius-$2^{14}$ discs are also certified. At the end
of every segment strict containment of these vertex discs in
the moving-root discs and bijectivity of the matching are checked.
They give the actual root paths up to homotopy: the matched
centre chords and the root paths are in the same disjoint convex
discs, so interpolate between them. The endpoint labels agree
on return to the common base configuration. Exact crossings of
the projected centre chords are sorted by rational crossing time;
distinct times, adjacent exchanges and the sign of the imaginary
separation are checked. The positive exchange has the right point
passing above the left one. The two words have lengths $66,40$,
from $2678,2211$ segments; the third word has length $26$, from
$1223$ segments. The certificate includes the negative control
of a displaced root seed.

Lift the chain of consecutive arcs to the compact double cover.
Orient the resulting cycles so the chain intersection matrix $J$
has superdiagonal $1$; non-neighbours are disjoint. The first
eight cycles have alternating intersection matrix of determinant
one, by the two-step determinant recurrence, hence form an
integral basis of genus-four homology. The ninth cycle is minus
the sum of cycles $1,3,5,7$, as is seen by pairing with the basis.
The elementary exchange on column cycles is represented by
$I+vv^{\mathsf t}J$, for the lifted arc $v$, and the inverse for
a negative exchange; later matrices act on the left. This is the
local vanishing-cycle twist for $y^2=x^2-s$ (equivalently $zw=s$).
A simultaneous reversal of twist convention conjugates these
matrices by the alternating sign diagonal in this chain marking;
the ninth arc line is preserved as well. The two lifts differ
by the hyperelliptic deck sign, which disappears on the exterior
square. The degree-drop control acts as $-I$ before the sheet
correction and trivially on the exterior square.

Use the integral Abel--Jacobi identification and Poincar\'e
duality to pass to cohomology; in the resulting marking the
alternating pairing is $J$. This avoids identifying the cycle
action with the dual action in an unrelated basis. Index the
$28$ exterior wedges lexicographically by $i<j$ and let $d$
be the row $(J_{ij})$. The primitive lattice is the kernel of
$d$: pairing a wedge with the polarization contraction gives
this row. Its first entry is $1$. Subtracting $J_{ij}$ times
the first wedge from every remaining wedge gives a saturated
basis of rank $27$. Restrict the exterior-square matrices to
that basis. The checker tests the intertwining identities,
the relations $A^2=B^7=I$, the rank and determinant above,
the cubic, the integrality of $Y,Z$ and the unit minor.
The controls $u,2u$ fail integrality.

The finite observations in this subsection refer to the accompanying
certificate bundle: the rational-disc verifier
\texttt{braid\_cert.py}, its exact integer witness, and the
small matrix program \texttt{proof.py}. The latter works from
the certified words, not from a fitted cubic commutant. The
runner \texttt{anc/run.py} checks the manifest, regenerates
the words, and compares the output and tensor witness with the
retained files. The geometric comparison above, including
the integral lifted-arc convention, is a named input of
Lemma~\ref{cyclic-order}. It should be independently refereed:
programs that share its arc description cannot establish it by
agreeing.

\begin{corollary}[Spectrum for the marked family]\label{marked-spectrum}
On \textup{(H1)} and the stated integral comparison in
Lemma~\ref{cyclic-order}, the positive values of $D$ on integral
Hodge classes of each full-group fibre are exactly the values
$1568N$ in Corollary~\ref{actual-spectrum}. The minimum is attained
on integral Betti Hodge classes. No assertion about the existence
of algebraic representatives, integral or rational, follows.
\end{corollary}
\begin{proof}
Combine Lemma~\ref{cyclic-order} with
Corollaries~\ref{necessary-spectrum} and~\ref{actual-spectrum}.
Appendix~\ref{app:seven} still supplies the independent
necessity statement on \textup{(H1)} alone.
\end{proof}

\subsection{Integral witnesses and the divisor correction}\label{sec:witness}
The certificate gives explicit integral middle tensors. For the
divided pairing $G$ in the same wedge marking, write $\vartheta$
for the column of upper-triangular entries of $-J^{-1}$. Then
\[
 G_{(ij),(kl)}=J_{ij}J_{kl}-J_{ik}J_{jl}+J_{il}J_{jk},
 \quad G\vartheta=3d^{\mathsf t},\quad
 \vartheta^{\mathsf t}G\vartheta=12,\quad |\det G|=3.
\]
These are the exterior expansion of $B_\Lambda$ from
Theorem~\ref{integral}. In the rational splitting into the
polarization line and primitive lattice use the block operator
$(c,x)$, written $T$ in exterior coordinates. The coefficient
matrix of its middle tensor is $L_T=TG^{-1}$. The retained
\texttt{witness.json} contains the two integral symmetric
matrices for $x=Z$ and $x=Y-3Z$; their sum corresponds to
$x=Y-2Z$. They are fixed by the two meridians, and are Hodge
on the full-group fibres by the identification of $K$ and the
polarized pairing. In the undivided normalization of
\eqref{intersection}, the checks are
\[
\begin{array}{c|r|r|r|r|r}
x&c&c_0&l&q&D\\\hline
Z&0&0&72&4896&1568\\
Y-3Z&6&12&-456&12960&1568\\
Y-2Z&6&12&-384&10656&1568
\end{array}
\]
The first two give a basis modulo saturated divisor products,
by Theorem~\ref{integral} and the determinant-$1$ change of
basis up to sign in the proof of Corollary~\ref{actual-spectrum}.
In primitive operator coordinates $(u,u^2)$ for $z_\alpha=2x$,
their columns are $(12,4)$ and $(-8,-12)$, of determinant $-112$.

There is also a useful comparison with primitive-only operators.
Write $\beta_x^{\rm prim}$ for the rational tensor of $(0,x)$.
Since $\vartheta\otimes\vartheta$ acts by $12$ on the line
and by zero on the primitive part for the divided pairing,
the two witnesses in this marking are
\[
 \beta_1=\beta_Z^{\rm prim},\qquad
 \beta_2=\beta_{Y-3Z}^{\rm prim}+\tfrac12\theta_1\theta_2.
\]
In particular the second pure primitive tensor has denominator
two, and the necessary correction within this one-dimensional
line is $1/2$ modulo $\Z$. This is exact: the coefficient of
$\theta\otimes\theta$ must differ from $1/2$ by an integer
because $\theta\otimes\theta$ is a primitive integral tensor.
The integer identities were checked once more in an integral
symplectic basis obtained by alternating Gram--Schmidt, with
the pairing computed by direct eightfold wedge expansion rather
than the displayed Pfaffian expression. Removing the half
correction fails integrality, whereas subtracting a full
$\theta_1\theta_2$ preserves it.

These are comparisons in Betti cohomology. If an independent
geometric construction supplies rational algebraic cycles with
the exact primitive operators and the polarization-line restriction,
one may compare their middle components by divisor corrections.
A correction by a rational divisor product does not prove integral
algebraic realizability; and the calculations do not produce
such geometric correspondences on a full-group fibre. The
separately identified CM sectors in Appendix~\ref{app:seven}
give a natural normalization for comparison, not a method of
lifting the CM cycles.

\appendix
\section{The multiplier order at conductor seven}\label{app:seven}
Sections A.1--A.5 prove the inclusion used in \S\ref{sec:spectrum} and
can be read independently of the rest of the paper. The optional
marked comparison in Section~\ref{oas:sec:marking} links the two routes.
The appendix notation is its own:
$M=H^1(X,\Q)$ is the $V$ of the main text, the modules $S_i$ are the $U_i$,
and the field $\Q(u)$ of Section~\ref{sec:int} is written $F$, to keep it apart
from the endomorphism field $K=\End_G(P)$. The exchange operators of
Section~\ref{sec:square} do not occur.

\subsection{Statement}\label{oas:sec:statement}
Let $C_t$ be the curve of genus four
\begin{multline}\label{oas:family}
 y^2=t\Bigl(\bigl(t-\tfrac{27}{16}\bigr)x^{10}-\tfrac{567}{64}x^9
 -\tfrac{189}{4}tx^8-\bigl(84t^2+\tfrac{189}{4}t\bigr)x^7-189t^2x^6\\
 -\tfrac{189}{2}t^2x^5+84t^3x^4+108t^3x^3-28t^4x\Bigr)
\end{multline}
of \cite[(1.1)]{BHPS}, smooth for $t\ne0,1$. Let $X$ be the Jacobian of
$C_t$ for a very general $t$. Put $M_\Z=H^1(X,\Z)$, $M=M_\Z\otimes\Q$ and
$\Lambda=H^2(X,\Z)=\Alt^2M_\Z$, let $\theta\in\Lambda$ be the principal
polarization and $G\subset\GL(M)$ the Hodge group. We assume one
imported statement.

\smallskip\noindent\textbf{(H1)} The fourfold
$X$ is of Mumford type \cite{Mumford}: there is an isomorphism
$M_\C\simeq S_1\otimes S_2\otimes S_3$, with $S_i$ the standard module of
the $i$-th factor of $\SL_2(\C)^3$, under which $G_\C$ is the image of
$\SL_2(\C)^3$; and $\Gal(\overline\Q/\Q)$ permutes the three factors
transitively.

\smallskip
Hypothesis \textup{(H1)} unpacks \cite[Theorems~1.2(i) and~4.15]{BHPS}, which
state that the family is a Shimura family of Mumford type. By the
construction recalled in \cite[\S2.1]{BHPS}, the Mumford--Tate group of a
very general fibre is then the group attached to a quaternion algebra over
a totally real cubic field, acting through the norm map on the tensor
product of the three standard representations, and the Galois group
permutes the three factors; it does so transitively because the centre of
the algebra is a field.
The author's paper \cite[Theorem~1.1]{GM} proves the same statement by
another route. It takes the equation of the family from \cite{BHPS}, but not
the uniformization, and it rests on exact computer algebra. The appendix
needs only one of the two proofs.

\smallskip
By Lemma~\ref{oas:sectors}, $\Alt^2M_\C=\C\theta\oplus W_1\oplus W_2\oplus W_3$
with the $W_i$ irreducible, of dimension nine and pairwise not
isomorphic. Let $P\subset\Alt^2M$ be the $G$-stable complement of
$\Q\theta$ and $K=\End_G(P)$. Then $K\otimes\C=\C^3$, and the transitive
permutation makes $K$ a cubic field. Let $\lambda_i\colon K\to\C$ be the
character by which $K$ acts on $W_i$. Put
\[
 P_\Z=P\cap\Lambda,\qquad R=\{x\in K:xP_\Z\subseteq P_\Z\}.
\]
Then $R$ is an order of $K$. Write $\zeta=e^{2\pi i/7}$, $L=\Q(\zeta)$,
$u=\zeta+\zeta^{-1}$, $F=\Q(u)$, $k=\Q(\sqrt{-7})\subset L$, and let
$\fp=(u-2)$ be the prime of $F$ above $7$.

\begin{theorem}\label{oas:main}
Assume \textup{(H1)}. Each $\lambda_i$ maps $K$ isomorphically onto $F$,
and
\[
 \lambda_i(R)\subseteq\Z+2\fp^2 .
\]
The order $\Z+2\fp^2$ has index $28$ in $\Z[u]$ and is stable under
$\Gal(F/\Q)$, so the statement does not depend on $i$.
\end{theorem}

The proof needs one fact about the family, which we prove.

\begin{proposition}\label{oas:fibre}
There are a smooth connected complex curve $S$, a point $0\in S$, a
non-constant map $\tau\colon S\to\mathbb A^1$ with $\tau(0)=1$, and an
abelian scheme $\mathcal A\to S$ such that $\mathcal A_s\simeq\Jac(C_{\tau(s)})$
for $s\ne0$ and
\[
 \mathcal A_0\simeq E\times B,\qquad j(E)=-3375,\qquad
 B=\Jac\bigl(y^2=x^7-3\bigr).
\]
\end{proposition}

Theorem~\ref{oas:main} concerns a lattice. Through Theorem~\ref{integral} it limits
which rational Hodge classes on $X\times X$ can be integral; it does not
say that any class is algebraic. It is the hypothesis $R\subseteq\Z+2\fp^2$ of
Corollary~\ref{necessary-spectrum}. The inclusion is sharp on the stated integral comparison of
Lemma~\ref{cyclic-order}, which gives $R=\Z+2\fp^2$. The idea of the
proof, to compress an integral operator to the mixed block at the fibre
with complex multiplication, and the congruence at seven that results,
come from the unpublished note \cite{Mod7}, where they are applied to a
hypothetical surface. Here the argument is stated for the multiplier ring
itself, so that no surface enters.

\subsection{Sectors and wedges}\label{oas:sec:sectors}
Let $S_1,S_2,S_3$ be complex planes with bases $p_i,q_i$ and let
$N=S_1\otimes S_2\otimes S_3$. For $v\in\{\pm1\}^3$ let $e_v$ be the pure
tensor with $p_i$ in the $i$-th place if $v_i=1$ and $q_i$ if $v_i=-1$.
We call two vertices of the cube $\{\pm1\}^3$ adjacent if they differ in
one coordinate and opposite if they differ in all three. On $N\otimes N$
let $\varepsilon_i$ exchange the two factors $S_i$. The $\varepsilon_i$
are commuting involutions, they commute with $\SL(S_1)\times\SL(S_2)
\times\SL(S_3)$, and $\varepsilon_1\varepsilon_2\varepsilon_3$ is the
exchange of the two factors $N$. So each $\varepsilon_i$ preserves
$\Alt^2N$, the space on which that exchange is $-1$, and
\[
 \varepsilon_i(e_v\wedge e_{v'})=e_w\wedge e_{w'},
\]
where $w,w'$ are obtained from $v,v'$ by exchanging their $i$-th
coordinates.

\begin{lemma}\label{oas:sectors}
\textup{(i)} $\Alt^2N=\Theta\oplus W_1\oplus W_2\oplus W_3$, where
$\Theta$ is the line on which all $\varepsilon_i=-1$ and $W_i$ is the
space on which $\varepsilon_i=-1$ and the other two are $+1$. As modules,
$\Theta$ is trivial and $W_i=\Alt^2S_i\otimes\Sym^2S_j\otimes\Sym^2S_k$,
$\{i,j,k\}=\{1,2,3\}$.

\textup{(ii)} If $v,v'$ differ in the coordinate $i$ only, then
$e_v\wedge e_{v'}\in W_i$.

\textup{(iii)} Let $v,v'$ agree in the coordinate $i$ only, and put
$\omega=e_v\wedge e_{v'}$ and $\omega'=\varepsilon_j\omega$. Then
$\omega'$ is the wedge of the two vertices adjacent to both $v$ and
$v'$, and
\[
 \omega=\tfrac12(\omega-\omega')+\tfrac12(\omega+\omega'),\qquad
 \omega-\omega'\in W_j,\quad\omega+\omega'\in W_k .
\]
\end{lemma}
\begin{proof}
(i) On $S_i\otimes S_i$ the exchange is $-1$ on $\Alt^2S_i$ and $+1$ on
$\Sym^2S_i$. On $\Alt^2N$ the product of the three signs is $-1$, which
leaves the four sign patterns stated. (ii) Here $\varepsilon_j$ and
$\varepsilon_k$ fix the wedge and $\varepsilon_i$ reverses its two
factors. (iii) Now $\varepsilon_i\omega=\omega$, hence
$\varepsilon_j\varepsilon_k\omega=-\omega$ and
$\varepsilon_k\omega=-\omega'$. So $\varepsilon_j$ is $-1$ and
$\varepsilon_k$ is $+1$ on $\omega-\omega'$, and conversely on
$\omega+\omega'$. Exchanging the $j$-th coordinates of $v,v'$ gives the
two vertices that agree with both in the coordinate $i$ and differ from
each in one coordinate.
\end{proof}

Under \textup{(H1)} we apply this with $N=M_\C$. The line $\Theta$ is
$\C\theta$, since $\theta$ is invariant.

\subsection{The fibre at \texorpdfstring{$t=1$}{t = 1}}\label{oas:sec:fibre}
\begin{proof}[Proof of Proposition~\ref{oas:fibre}]
Write $f(x,t)$ for the right side of \eqref{oas:family}. The following
identities are exact computations; the program is in the evidence
package.
\begin{gather}
 \operatorname{disc}_xf=2^{20}3^{36}7^{10}\,t^{54}(t-1)^{12},\label{oas:disc}\\
 f(x,1)=-\tfrac1{64}\,x\,(x+2)^7\,(44x^2-49x+14),\label{oas:atone}\\
 (x'-1)^{10}f\bigl(\tfrac2{x'-1},t\bigr)\Big|_{x'=s^2X,\ t=1+s^7}
 =s^{14}g(X,s),\qquad g(X,0)=-1152\,(X^7-3),\label{oas:tail}
\end{gather}
with $g\in\Q[X,s]$. Identity \eqref{oas:disc}, multiplied by $2^{16}$ for
genus four, is the discriminant printed in \cite[\S4]{BHPS}; this
confirms our transcription of \eqref{oas:family}.

Let $\OO$ be the local ring at $s=0$ of the line with coordinate $s$,
mapped to the $t$-line by $t=1+s^7$, and let $C$ be the curve
\eqref{oas:family} over its fraction field. The scheme
$y^2=f(x,1+s^7)$ over $\OO$ is integral and flat, and by \eqref{oas:atone}
its special fibre is reduced. With $y=y_1(x+2)^3$ that fibre is
birational to $y_1^2=-\frac1{64}x(x+2)(44x^2-49x+14)$, a curve $E$ of
genus one with $j(E)=-3375$ (computed). In the coordinates $X,Y$
given by $x=2/(s^2X-1)$ and $y=s^7Y/(s^2X-1)^5$, the curve $C$ is
$Y^2=g(X,s)$ by \eqref{oas:tail}; this scheme over $\OO$ has the reduced
special fibre $Y^2=-1152(X^7-3)$, a curve $B'$ of genus three,
isomorphic over $\C$ to $y^2=x^7-3$. After completion and normalization,
$C$ has two normal proper models over $\OO$ whose special fibres contain
reduced components birational to $E$ and to $B'$.

By the stable reduction theorem \cite[Corollary~2.7]{DM} there are a smooth curve $S$
with a point $0$, finite over the $s$-line near $s=0$, and a stable model
$\mathcal C$ of $C$ over the local ring $\OO'$ of $S$ at $0$. The two
equations above, read over $\OO'$, have the same special fibres. These
are reduced, so a uniformizer of $\OO'$ generates the maximal ideal of
the local ring at the generic point of each: that ring is a discrete
valuation ring, and its residue field is the function field of $E$,
respectively of $B'$. Away from its nodes $\mathcal C$ is smooth over $\OO'$, hence regular. At a
node it is formally $z_1z_2=\varpi^n$, for a uniformizer $\varpi$ of $\OO'$ and
some $n\ge1$, and it is singular there exactly when $n\ge2$. Blowing up the
singular points repeatedly gives a regular model $\mathcal C'$, in which each such
node is replaced by a chain of $n-1$ projective lines \cite[p.~85]{DM}; see also
\cite[\href{https://stacks.math.columbia.edu/tag/0CDE}{Tag 0CDE}]{Stacks}.
Let $\mathcal Y$ be a regular model of $C$ over $\OO'$ which dominates $\mathcal C'$
and both normalized models; it exists by resolution of singularities, as in
\cite[pp.~87--88]{DM}. It has two components with the function fields of $E$ and
of $B'$. The proper birational morphism $\mathcal Y\to\mathcal C'$ is a composition of
blowings up of closed points
\cite[\href{https://stacks.math.columbia.edu/tag/0C5R}{Tag 0C5R}]{Stacks}.
So $\mathcal Y\to\mathcal C'\to\mathcal C$ contracts only rational curves, and neither of
the two components, whose genera are one and three, is contracted. Hence the
special fibre $\mathcal C_0$ has components birational to $E$ and to
$B'$. It is a
connected nodal curve of arithmetic genus
\[
 4=\sum_Z g(\widetilde Z)+b_1(\Gamma),
\]
the sum over its components and $\Gamma$ its dual graph. Since
$1+3=4$, every other component is rational and $\Gamma$ is a tree, so
all components are smooth. A rational component of a stable curve
carries at least three nodes, and an end of the tree carries one. Hence
every end is $E$ or $B'$. A tree with more than one vertex has at least
two ends, and a tree with exactly two ends is a path. So the tree is a
path from $E$ to $B'$. An inner vertex would be a rational component
with two nodes, so there is none, and $\mathcal C_0$ is $E\cup B'$ with
one node.

For a stable curve over a base, $\Pic^0$ is a semi-abelian scheme
\cite[\S9.4, Theorem~1]{BLR}, and
over a point it is an extension of the product of the Jacobians of the
normalized components by a torus of rank $b_1(\Gamma)$
\cite[\S9.2, Example~8]{BLR}. Here
the rank is zero. So $\Pic^0_{\mathcal C/\OO'}$ is an abelian scheme with
generic fibre $\Jac(C)$ and special fibre $E\times\Jac(B')$. It extends
to an abelian scheme over a neighbourhood of $0$ in $S$. Shrink $S$ to
that neighbourhood and let $\tau$ be the composite of $S\to\mathbb A^1_s$
with $s\mapsto1+s^7$.
\end{proof}

\begin{remark}
The curve $E$, the curve $y^2=x^7-3$ and the degree seven are those of
\cite[Lemma~4.9]{BHPS}, whose changes of variables we have used. That
the Jacobian of the limit is the product is stated there in Remark~4.7.
Replacing $s^7$ by $s^6$ in \eqref{oas:tail} leaves a constant and no curve.
\end{remark}

\emph{Earlier work on this fibre.} The product $E\times B$ was studied long
before the family was written down. Over $\C$ the curve $y^2=x^7-3$ is isomorphic
to $y^2=x^7-1$ and, on completing the square, to $y^7=x(1-x)$. Shioda
\cite[Example~6.5]{Shioda} takes the Jacobian of $y^2=x^7-1$ times an elliptic
curve with complex multiplication by $\Q(\sqrt{-7})$, which is $E\times B$ up to
isogeny. Shioda shows that its Hodge classes of codimension two are not all generated by
divisors, and that it satisfies the Hodge conjecture (see also Theorem~4.4
there). Silverberg and Zarhin \cite[Example~4.2]{SZ} take the Jacobian of
$y^7=x(1-x)$ times a quadratic twist of $X_0(49)$, with the model
$y^2+xy=x^3-x^2-2x-1$, and determine the smallest field over which the
$\ell$-adic monodromy group of the product is connected. This elliptic curve has
$j$-invariant $-3375$, so over $\C$ each of their products is isomorphic to
$E\times B$. Gallese and Lombardo confirm that result numerically for several
twists \cite[Example~10.4]{GL}. In their Example~10.2 they compute the
corresponding field for another member of the family \eqref{oas:family} with
complex multiplication, one whose Jacobian is simple.

\emph{Fibres of this kind in general.} Noot
\cite[Propositions~3.3, 3.7 and~3.9]{NootFam} finds the CM types of all the
fibres with complex multiplication in Mumford's families. Up to isogeny such a
fibre is simple or is the product of an elliptic curve and a simple threefold. In
the proof for the second case the weights of the elliptic curve are two opposite
vertices of the cube and those of the threefold are the other six, as in
Lemma~\ref{oas:cube}. The endomorphism algebra of the fibre at $t=1$ is derived from
Noot's results in \cite[Corollary~4.6]{BHPS}. An earlier paper of Noot
\cite[Corollary~4.4]{Noot} concerns reduction at the finite places of a number
field. An abelian fourfold whose $\ell$-adic Galois representation is of
Mumford's type has potentially good reduction at every such place, and the
reduction is absolutely simple, or geometrically isogenous to the product of an
elliptic curve and an absolutely simple threefold, or isogenous to the fourth
power of a supersingular elliptic curve. The proofs in this appendix use none of the results in these two paragraphs.

\subsection{Weights at the fibre with complex multiplication}\label{oas:sec:weights}
Choose $s_1\in S$ with $\tau(s_1)$ very general and a path from $s_1$ to
$0$. Parallel transport in $R^1\pi_*\Z$ of $\mathcal A\to S$ identifies
$M_\Z$ with
\[
 H^1(E\times B,\Z)=U\oplus V,\qquad U=H^1(E,\Z),\quad V=H^1(B,\Z).
\]
It carries $G$ to a group, still written $G$, which contains the Hodge
group $H_0$ of $E\times B$ \cite[\S2.7]{MO}, stated there for Mumford--Tate
groups; for the constancy of the group outside a meagre set see also
\cite[Lemma~4]{Andre} and, with its relation to monodromy,
\cite[Proposition~7.5]{De}. The inclusion of Hodge groups follows from that of
Mumford--Tate groups. For a complex abelian variety the Mumford--Tate group, viewed
in $\GL(H^1)$, is generated by the homotheties and the Hodge group. The Hodge group
is connected and preserves a polarization, so it lies in $\SL(H^1)$, and it is the
identity component of the intersection of the Mumford--Tate group with $\SL(H^1)$;
compare \cite[(4.9) and~(5.8)]{Notes}. Parallel transport carries $\SL(H^1)$ to
$\SL(H^1)$, so it preserves the inclusion of these identity components. All the objects of \S\ref{oas:sec:statement} are
carried along, and \textup{(H1)} still holds.

The curve $E$ has complex multiplication by $\OO_k$, the order of
discriminant $-7$, of which $-3375$ is the $j$-invariant. We embed $k$
in $\C$ by its action on $H^{1,0}(E)$. Then $U_\C=U_+\oplus U_-$ with
$U_+=H^{1,0}(E)$ and $U_-=H^{0,1}(E)$, on which $\OO_k$ acts by the
identity and by conjugation. The automorphism $(x,y)\mapsto(\zeta x,y)$
of $y^2=x^7-3$ has a quotient of genus zero, so it makes $V$ a module
over $\Z[\zeta]$. Let $V_a\subset V_\C$ be the line on which it acts by
$\zeta^a$, $a\in\Gamma=(\Z/7)^\times=\Gal(L/\Q)$. The forms
$x^{a-1}dx/y$, $a=1,2,3$, show
\[
 H^{1,0}(B)=V_1\oplus V_2\oplus V_3 .
\]
Both $\OO_k$ and $\Z[\zeta]$ are principal, and $U$, $V$ are torsion-free
of rank one over them. Hence
\begin{equation}\label{oas:free}
 U\otimes_\Z V\ \text{is free of rank one over}\ \fO=\OO_k\otimes_\Z\Z[\zeta].
\end{equation}

\begin{lemma}\label{oas:cube}
\textup{(i)} $H_{0,\C}$ acts on the eight lines $U_\pm,V_a$ by eight
distinct characters.

\textup{(ii)} A maximal torus $T$ of $G_\C$ containing $H_{0,\C}$ has
these lines as its weight lines. With $p_i,q_i$ weight vectors of $T$
in $S_i$, they are the lines $\C e_v$ of \S\ref{oas:sec:sectors}.

\textup{(iii)} As vertices of the cube, $U_+$ and $U_-$ are opposite,
$V_a$ and $V_{-a}$ are opposite, and each $V_a$ is adjacent to exactly
one of $U_+,U_-$. The three neighbours of $U_+$ differ from it in three
different coordinates.
\end{lemma}
\begin{proof}
The group $H_0$ commutes with the endomorphisms of $E\times B$, because
they are Hodge classes. The eight lines are the joint eigenlines of
$\OO_k$ and $\Z[\zeta]$ on $U_\C\oplus V_\C$, for eight different
characters, so $H_{0,\C}$ preserves each of them.
Let $\mu\colon\C^\times\to\GL(M_\C)$ act by $z$ on $H^{1,0}$ and by
$z^{-1}$ on $H^{0,1}$. It takes values in $H_0(\C)$, and so does each
conjugate $g\mu$, $g\in\operatorname{Aut}(\C)$, because $H_0$ is defined
over $\Q$. The eight lines are defined over $L$, and $g$ moves them
through its image in $\Gamma$: $gV_a=V_{ga}$, and $gU_\pm=U_\pm$ exactly
when $g$ lies in $\Gal(L/k)=\{1,2,4\}$. Put
$\sig(\ell)=\{g\in\Gamma:g^{-1}\ell\subset H^{1,0}\}$. Then $g\mu$ acts
on $\ell$ by $z$ if $g\in\sig(\ell)$ and by $z^{-1}$ otherwise, and
\[
\begin{array}{c|cccccccc}
 \ell&U_+&U_-&V_1&V_2&V_3&V_4&V_5&V_6\\\hline
 \sig(\ell)&124&356&145&123&135&246&456&236
\end{array}
\]
since $\sig(V_a)=a\{1,2,3\}^{-1}=a\{1,4,5\}$. The eight sets differ,
which is (i). For (ii), $T$ commutes with $H_{0,\C}$, so it preserves
the eight lines; its weights on $S_1\otimes S_2\otimes S_3$ are the
eight vertices, each of multiplicity one.

(iii) Each set in the table contains exactly one of $a,-a$ for
$a=1,2,3$. So $\chi\mapsto(\langle\chi,g\mu\rangle)_{g=1,2,3}$ is a
linear map from the character space of $T$ to $\Q^3$ that sends the
eight weights onto the eight points $(\pm1,\pm1,\pm1)$. The character space has dimension three, so the map is bijective. A
linear bijection carries the convex hull of the eight weights, a
parallelepiped, onto the convex hull of their images, the standard
cube, and so edges to edges.
Adjacency can thus be read in the table: $U_+$ is $(+,+,-)$, $U_-$ is
$(-,-,+)$, and the neighbours of $U_+$ are $V_2=(+,+,+)$,
$V_1=(+,-,-)$ and $V_4=(-,+,-)$. The sets $\sig(V_a)$ and
$\sig(V_{-a})$ are complementary. In a cube every vertex other than two
opposite ones is adjacent to exactly one of them.
\end{proof}

\subsection{Proof of Theorem~\ref{oas:main}}
Let $x\in R$. The lattice $\Lambda=\Alt^2(U\oplus V)$ is the direct sum
of $\Alt^2U$, $\Alt^2V$ and the image $N$ of $U\otimes V$ under
$a\otimes b\mapsto a\wedge b$.

\emph{Step 1: $N$ is a direct summand of $P_\Z$.} By
Lemma~\ref{oas:cube}, $N_\C$ is spanned by the twelve wedges
$e_{U_\pm}\wedge e_{V_a}$. None has weight zero, because $V_a$ is not
opposite to $U_\pm$. The line $\C\theta$ has weight zero, so these
wedges lie in $P_\C$, and $N\subseteq P\cap\Lambda=P_\Z$. Since $N$ is a
direct summand of $\Lambda$,
\[
 P_\Z=N\oplus\bigl(P_\Z\cap(\Alt^2U\oplus\Alt^2V)\bigr).
\]
Let $\pi$ be the projection of $P_\Z$ onto $N$ and put $c=\pi\circ x|_N$.
Then $c$ is an endomorphism of the lattice $N$.

\emph{Step 2: $c$ is diagonal on the twelve lines.} Fix $a$. Of the two vertices $U_\pm$ let $U'$ be the one adjacent to
$V_a$, differing from it in the coordinate $i$, and $U''$ the other. By
Lemma~\ref{oas:sectors}(ii) the wedge $e_{U'}\wedge e_{V_a}$ lies in $W_i$,
so $x$ multiplies it by $\lambda_i(x)$. The vertex $U''$ agrees with
$V_a$ in the coordinate $i$ only. For $\omega=e_{U''}\wedge e_{V_a}$,
Lemma~\ref{oas:sectors}(iii) gives
\[
 x\omega=\tfrac12\bigl(\lambda_j(x)+\lambda_k(x)\bigr)\omega
 +\tfrac12\bigl(\lambda_k(x)-\lambda_j(x)\bigr)\omega' ,
\]
where $\omega'$ is a wedge of two vertices adjacent to $U''$.
Those vertices are of the form $V_b$, so $\omega'\in\Alt^2V_\C$ and
$\pi$ kills it. Writing $\Tr=\Tr_{K/\Q}=\lambda_1+\lambda_2+\lambda_3$,
\begin{equation}\label{oas:eigen}
 c=\lambda_i(x)\ \text{on}\ U'\otimes V_a,\qquad
 c=\tfrac12\bigl(\Tr x-\lambda_i(x)\bigr)\ \text{on}\ U''\otimes V_a .
\end{equation}

\emph{Step 3: $c$ lies in $\fO$.} The twelve lines are the joint
eigenlines of $k\otimes L$ on $N_\C$, so $c$ commutes with $\fO$. By
\eqref{oas:free}, $c$ is multiplication by an element of $\fO$. On
$U_+\otimes V_a$ and $U_-\otimes V_a$ the element
$\kappa\otimes\ell$ acts by $\kappa\,g_a(\ell)$ and
$\overline\kappa\,g_a(\ell)$, $g_a\in\Gamma$. With
$\OO_k=\Z[w]$, $w-\overline w=\sqrt{-7}$, the element
$1\otimes\alpha+w\otimes\beta$ has the two values
$g_a(\alpha)+wg_a(\beta)$ and $g_a(\alpha)+\overline wg_a(\beta)$.
Hence the pair $(c_1,c_2)$ of eigenvalues of $c$ on these two lines
satisfies
\begin{equation}\label{oas:cong}
 c_1,c_2\in\Z[\zeta],\qquad c_1-c_2\in\sqrt{-7}\,\Z[\zeta].
\end{equation}

\emph{Step 4: the three conditions.} Fix $i$ and choose $a$ so that
$V_a$ is the neighbour of $U_+$ in the coordinate $i$
(Lemma~\ref{oas:cube}(iii)). Put $\xi=\lambda_i(x)$. By \eqref{oas:eigen} and
\eqref{oas:cong},
\[
 \xi\in\Z[\zeta],\qquad\tfrac12(\Tr x-\xi)\in\Z[\zeta],\qquad
 \tfrac12(3\xi-\Tr x)\in\sqrt{-7}\,\Z[\zeta].
\]
The vertex $V_{-a}$ is opposite to $V_a$, so it is the neighbour of
$U_-$ in the coordinate $i$, and $c=\xi$ on $U_-\otimes V_{-a}$ too.
That line is the complex conjugate of $U_+\otimes V_a$, and $c$ is a
real operator. So $\xi$ is real, and $\xi\in\Z[\zeta]\cap\R=\Z[u]$.
The order $R$ spans $K$, so $\lambda_i(K)\subseteq F$; both are cubic
fields, so $\lambda_i\colon K\to F$ is an isomorphism and
$\Tr x=\Tr_{F/\Q}\xi$. Finally $\sqrt{-7}\,\Z[\zeta]$ is the cube of the
prime $(1-\zeta)$, whose square is $\fp\Z[\zeta]$, so
$\sqrt{-7}\,\Z[\zeta]\cap F=\fp^2$. We have shown
\begin{equation}\label{oas:three}
 \xi\in\Z[u],\qquad\tfrac12(\Tr\xi-\xi)\in\Z[u],\qquad
 \tfrac12(3\xi-\Tr\xi)\in\fp^2 .
\end{equation}

\emph{Step 5: arithmetic.} By the second condition
$\xi\in\Z+2\Z[u]$; write $\xi=n+2y$ with $n\in\Z$, $y\in\Z[u]$. Then
$\frac12(3\xi-\Tr\xi)=3y-\Tr y$. Modulo $\fp^2$ we have
$y\equiv m+m'(u-2)$ with integers $m,m'$. The trace maps $\fp$ into
$\fp\cap\Z=7\Z\subset\fp^2$ and $\Tr(u-2)=-7$, so
$\Tr y\equiv3m$ and
\[
 3y-\Tr y\equiv3m'(u-2)\pmod{\fp^2}.
\]
This lies in $\fp^2$ exactly when $7$ divides $m'$, that is when
$y\in\Z+\fp^2$. So $\xi\in\Z+2\fp^2$. The index is $28$ because $\Z$ has
index $4$ in $\Z[u]/2$ and index $7$ in $\Z[u]/\fp^2$. \qed

\begin{remark}
Conversely every element of $\Z+2\fp^2$ satisfies \eqref{oas:three}. The
mixed block therefore gives this order and no smaller one. That $R$ is
not smaller follows, on the marked integral comparison, from
Lemma~\ref{cyclic-order}.
\end{remark}

\subsection{Comparison with the marked cubic generator}\label{oas:sec:marking}
This subsection is not used for Theorem~\ref{oas:main}; it links
its three CM sectors with the generator of
Lemma~\ref{cyclic-order}. We give the local chart as an additional
verification of the compact-type model in
Proposition~\ref{oas:fibre}, retaining the original stable-reduction
argument separately.

Put $b=1+2/x$ and $t=1+s^7$, and write
\[
 F_0(b,s)=(b-1)^{10}f\bigl(2/(b-1),1+s^7\bigr).
\]
Exact expansion gives $F_0(b,0)=-8b^7(7b^2-63b+144)$,
and every monomial $b^js^i$ of $F_0$ satisfies $2j+i\ge14$.
Modify the base by blowing up $(b,s^2)$: the tail chart is
$b=s^2X$, and the chart at the intersection of the two components
is $bw=s^2$. In the latter chart $F_0=b^7h$ with $h$ a unit
at the node, of constant term $-1152$. Indeed for $j<7$,
replace $s^{14-2j}$ by $(bw)^{7-j}$ and factor out $b^7$.
Extract the analytic square root of $h$ and divide the transformed
ordinate by $b^3\sqrt h$. Its square is $b$. In the normalization
one obtains
\[
 b=z^2,\qquad w=v^2,\qquad zv=s.
\]
This is a regular nodal smoothing. The separated main and tail
charts are the smooth double covers in
\eqref{oas:atone}--\eqref{oas:tail}, with the main branch at
infinity simple and the node a simple ramification on each.
Together with the original smooth charts away from the collision,
the normalized proper double cover has exactly the two
positive-genus components joined at this separating node.
This also shows directly the inertia on the limiting $H^1$.

The base change action $s\mapsto\zeta s$ fixes the main component
and takes $X\mapsto\zeta^{-2}X$ on the tail, fixing the tail
ordinate divided by $s^7$. Since the node is separating, nearby
$H^1$ identifies with the direct sum of the two component
$H^1$'s, equivariantly for this action (the twist of the separating
circle is trivial on $H^1$). Taking the access path of the
certified meridian about $1$, the corresponding operator has
eigenvalue $1$ on $U_\pm$ and $\zeta^{\pm 2a}$ on $V_a$,
where the sign is common and allows inverse transport. Only
traces insensitive to this sign are used below.

By Lemma~\ref{oas:cube} index the sectors by neighbours
$a=1,2,4$ of $U_+$. The neighbour ratios of the meridian are
$\zeta^{\pm2a}$ and have product one. Taking square roots of
the inverse ratios with product one describes the action in
the tensor torus: the eigenvalues at the other vertices agree
by opposition. Thus on the nine-dimensional sector indexed by
$a$ its trace at the $m$-th power is
\[
 \prod_{j\in\{1,2,4\},\ j\ne a}
     (1+\zeta^{2mj}+\zeta^{-2mj}).
\]
The cubic generator of Lemma~\ref{cyclic-order} has eigenvalues
$\zeta^{2^ia}+\zeta^{-2^ia}$ on these sectors for one common
$i=0,1,2$: the subgroup $\{1,2,4\}$ of
$\operatorname{Gal}(L/\Q)$ permutes the neighbours and the three
real conjugates cyclically. Reduction of the traces in the real
cubic gives
\[
\begin{array}{c|rrr}
i&\Tr_{P}(u B)&\Tr_{P}(u B^2)&\Tr_{P}(u B^4)\\\hline
0&-2&5&-2\\1&-2&-2&5\\2&5&-2&-2
\end{array}
\]
where $\Tr_P$ denotes the ordinary $27$-dimensional trace.
The exact marked matrices give $(-2,5,-2)$, selecting $i=0$.
If the homological convention is inverted, the same traces
result. Hence the sector whose neighbour is the antiholomorphic
$V_4$ has generator eigenvalue $\zeta^4+\zeta^{-4}$.
This fixes the cyclic label relative to the access path and
the stated CM marking, not an absolute period gauge. It does
not assert that any flat class comes from a cycle on a
non-CM fibre. The local chart and the trace comparison require
separate review; neither is used in the index computation.

\section*{Checks and disclosure}
From the root of the extracted source ZIP, run \texttt{python3 -I -B anc/run.py}.
See \texttt{anc/reproduction.json} for versions and \texttt{anc/replay.log} for the expected output.
The version~1 programs test the split projectors, tensor ranks and quartic,
odd-degree examples and integral lattice calculations. The tests include
repeated eigenvalues and incorrect signs. They give no geometric existence
result. The additional norm-spectrum module was checked by a separate ChatGPT session in
exact integer arithmetic on 10,201 coordinate pairs, 1,681 cubic trace
examples and all positive integers through 10,000, with negative controls.
These finite tests supplement the proof, not the marked geometric input.
The present preprint candidate was compiled with pdf\TeX{} on 29 December 2026.
The Lean module \texttt{NormSpectrum.lean}, which states only the
elementary identities behind Corollaries~\ref{necessary-spectrum}
and~\ref{actual-spectrum}, was compiled on 23 December 2026 with Lean 4.19.0
and Mathlib v4.19.0, built from source with
the import narrowed to the tactics used. Its six theorems depend only on
the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. It formalizes no statement of Hodge theory.
Corollary~\ref{index} was added after the first round of reviews and
was refereed once, on 23 December 2026. Corollaries~\ref{necessary-spectrum}
and~\ref{actual-spectrum} were reviewed that day by Gemini, which had no drafting role.
A separate ChatGPT session that had drafted the results checked them with its own program.
Neither reported a failed step. The version~9 join to Appendix~A was
reviewed on 25 December by ChatGPT, a participant in the earlier work.
A second AI review, of \S\ref{sec:hyp} and Appendix~\ref{app:seven} as they stood in
version~9, reached the author on the same day without its author's name. It reported no
wrong step and asked for three small repairs. It says that its author had refereed
earlier versions, so it is not a fresh reading. The new proof and witnesses in
version~10, and the repairs in version~10.1, await independent review.
On 26 December 2026 the new proof was checked again by Claude, by ChatGPT and by Dot
(a separate ChatGPT session), and the repairs by Claude and by ChatGPT. None reported a
failed step on the stated inputs. ChatGPT had drafted the proof and Claude the repairs, so
these checks are not independent, and no human has reviewed either passage.
On 27 December 2026 a Gemini session reviewed Lemma~\ref{cyclic-order},
Corollary~\ref{marked-spectrum}, Section~5.5 and Section~A.6 and reported no failed step
on the stated inputs. It took the braid words as given and did not check the certificate.
The historical version~1 review logs are separate from this archive.

\emph{Version 10: certificate and second-basis check.}
The original rational-disc witness and checker are included. The AI session that produced the original certificate is unconfirmed.
Three tracking calculations use a common lifted-arc description:
the first is numerical on the quadratic twist obtained by
multiplying \eqref{oas:family} by $64/t$, which leaves the exterior
square unchanged; the second certifies the braid by rational discs
at $t=2$; the third uses the second's basepoint and arc convention
with two numerical projections at 60 digits. Only the second and
the new finite matrix calculation enter Lemma~\ref{cyclic-order}.
On 25 December the wrapper replayed all $6112$ certified segments
and reproduced the words, \texttt{proof.log} and \texttt{witness.json}.
The new \texttt{check\_divisor.py} checks the same witness in a
second symplectic basis by direct wedge products, not by a new
monodromy computation. No long tracks or Lean rebuild were run;
the two earlier skipped FLINT jobs remain unverified by that replay.
Dot denotes a separate ChatGPT session. The geometry-to-integral
comparison, local chart and trace labels await independent human
review. Versions of the manuscript have been circulated for specialist review.
On 29 December 2026 the original suite reproduced its archived transcript byte for byte.
For this distribution, ChatGPT translated the JavaScript norm check into Python.
All 15 output fields agreed. Only the name and output format of that check differ in
the new transcript. These computations do not constitute independent human review.

\emph{The appendix: imported.} Hypothesis \textup{(H1)} unpacks the main
theorem of \cite{BHPS}, a preprint, through the construction recalled in
its \S2.1; both were read at first hand in the arXiv text. For the
representation see also \cite[Proposition~4.2, pp.~897--898]{Moonen},
which is Proposition~4.8 in version~1 on the arXiv. Claude read both
versions on 24 December 2026.

\emph{The appendix: proved there.} Proposition~\ref{oas:fibre}, on identities
\eqref{oas:disc}--\eqref{oas:tail}. These were verified by exact computer
algebra in \emph{fibre\_at\_one.py}. The combinatorial and
arithmetic statements of Lemma~\ref{oas:sectors}, Lemma~\ref{oas:cube} and
Step~5 were checked by a separate program,
\emph{order\_argument.py}: the table of signatures, the
exchange operators on all $28$ wedges, relation \eqref{oas:cong} on $400$
random elements, and the equivalence of \eqref{oas:three} with membership in
$\Z+2\fp^2$ on $15{,}625$ triples, with failing controls. A second
program, written independently for the review described below,
reproduced \eqref{oas:atone}, \eqref{oas:tail}, the $j$-invariant, the table of
signatures and the last equivalence, and confirmed \eqref{oas:disc} at
$t=2,3,5$. These finite tests support the proofs and do not replace
them.

\emph{The appendix: standard facts.} The proof uses: stable reduction
\cite{DM}; the resolution of the nodes of a stable model \cite{DM} and the
factorization of birational morphisms of regular surfaces \cite{Stacks}; the
structure of $\Pic^0$ of a stable curve \cite{BLR}; the behaviour of the
Hodge group in a family \cite{MO}; that the order of discriminant $-7$ has
$j=-3375$; and that $\Q(\sqrt{-7})$ and $\Q(\zeta_7)$ have class number
one. Claude read the places cited in \cite{DM}, \cite{BLR} and \cite{MO} at the
source on 24 December 2026, and pp.~85 and 87--88 of \cite{DM}, \S2.7 of \cite{MO}, the
two tags of \cite{Stacks} and items (4.9) and (5.8) of \cite{Notes} on 25 December 2026.
Earlier versions cited a textbook of Q.~Liu for the relation between regular and stable
models, from search excerpts only; the argument in \S\ref{oas:sec:fibre} does not need it.

\emph{Other sources.} The following was read by Claude on 24 December
2026: \cite{GalluzziKS} in full; the introduction and Theorem~1.3 of \cite{Li}; Theorems~7
and~14 of \cite{BB}, in the web text of version~7; and \cite{Saller} in
part, including Theorem~B, Theorem~4.8(c) and Remarks~4.5 and~4.6. No
proof in these four was checked. The papers \cite{Hazama} and \cite{MZ95} have
not been read; they are cited through \cite{Galluzzi} and \cite{MZ}.

\emph{Sources added in the two drafts numbered~8.} For the first, Claude read
the following on 25 December 2026: \cite{SZ}, in the arXiv text (version~2); \cite{Noot}, in the author's
copy; Sections~3 to~5 of \cite{NootFam}, in the author's copy; Section~10
of \cite{GL}; and Theorem~4.4 and Example~6.5 of \cite{Shioda}. The numbers
given for \cite{SZ}, \cite{Noot} and \cite{NootFam} are those of these copies
and were not compared with the journals. No proof in these five was checked. The
two isomorphisms of curves and the $j$-invariant stated at the end of
\S\ref{oas:sec:fibre} were checked by Claude in exact arithmetic for that draft.
For the second, Claude read, on the same day, \S1 and \S\S3--5 of
\cite{Zheng}, \S2.3 of \cite{BHPS}, item (5.9) of \cite{Notes}, and the
statements of the main theorems of \cite{OpenAI} and \cite{vHS}. No proof in
\cite{Zheng}, \cite{OpenAI} or \cite{vHS} was checked.

\emph{The appendix: review.} The appendix was first circulated as a
separate note. Its first version was checked on 23 December 2026 by two AI
systems other than the one that prepared it: Gemini for
Proposition~\ref{oas:fibre} and Step~5; and Muse, for the whole text, with
its own programs. Neither reported a failed implication. Explanations
supplied in the second review were then added in \S\ref{oas:sec:fibre} and in
the proof of Lemma~\ref{oas:cube}; no statement changed.

Created with the help of my AI assistant. ChatGPT contributed substantially to the arguments,
literature comparison, computations and exposition. This draft revises
the earlier private Note II and incorporates wording repairs from the
Claude referee (21 December 2026) and the integral checks by Muse and by a separate session of ChatGPT.
Version~3 was prepared by Claude on 23 December 2026: type size,
references and their verification, notation and this statement. No
theorem or proof was changed. Version~4 replaces the conditional
subsection on the spectrum by a necessity statement and an attainment
statement, drafted by ChatGPT and integrated by Claude, after a
computation of the multiplier ring in a separate session of ChatGPT.
Version~5, prepared by Claude on 24 December 2026, adds the appendix,
rests the inclusion on it and adds credits; no theorem, corollary or
proof of Sections~1--5 was changed.
Version~6, prepared by Claude on the same day, corrects citations, adds
credits and updates this statement; no theorem, corollary, formula or
step of a proof was changed.
Version~5.1 (25 December 2026) changes only the account of the equality
in \S\ref{sec:hyp}: the third determination of the monodromy and the
replay of the second were made by Muse on 24 December 2026.
Version~7, prepared by Claude on 25 December 2026, combines versions~5.1
and~6, each made from version~5, and adds nothing else.
Three drafts were then made separately from version~7 on the same day, all by
Claude. Version~7.1 corrects the account of who checked
Corollaries~\ref{necessary-spectrum} and~\ref{actual-spectrum}: the
program check was made by ChatGPT, which drafted them. Only Gemini had
no drafting role in these results. The other two were both numbered~8. The first adds
the credits to Shioda, Silverberg and Zarhin, Noot, and Gallese and Lombardo.
The second adds the credits to \cite{GM}, \cite[Theorem~1.1]{Zheng},
\cite{OpenAI}, \cite{vHS} and \cite{Notes}, and a sentence to the abstract.
Version~9, prepared by Claude on the same day, combines the three. No theorem,
corollary, formula or step of a proof was changed in any of the four.
In the appendix, the compression to
the mixed block and the congruence are from the unpublished note
\cite{Mod7}, drafted with ChatGPT as lead; the formulation through the
order $\fO$ and for the multiplier ring, the proof of
Proposition~\ref{oas:fibre} and the text of the appendix were prepared by
Claude on 23 December 2026.
Version~10 (25 December 2026, ChatGPT) is a separate candidate on
the author's instruction: the CM inclusion is retained, with the
cyclic-vector proof, middle tensors, second-basis correction check
and marked CM comparison added. Versions~9 and~10 are to be refereed
in tandem; no geometric existence or non-CM claim was added.
Version~10.1, prepared by Claude on the same day, is version~10 with two of the three
repairs asked for by the second review of version~9. In \S\ref{oas:sec:fibre} the passage
to the stable model is argued from sources that were read. In \S\ref{oas:sec:weights} the
step from Mumford--Tate groups to Hodge groups is written out. The third repair, to the
account of the three determinations of the monodromy, was already in version~10. No
theorem, lemma, corollary, displayed formula or other step of a proof was changed.
Version~10.2, prepared by Claude on 28 December 2026, is version~10.1
with wording changes chosen by the author. The integral comparison is called stated;
this is the only change in the statements of Lemma~\ref{cyclic-order}
and Corollary~\ref{marked-spectrum}. The account of the checks was corrected and
the checks of 26 and 27 December were added. No formula or step of a proof was changed.
The present preprint candidate applies those documented changes to the retained version~10.1
source and updates the evidence instructions, AI disclosure and publication status.
The paper has yet to receive independent human review. The author is responsible for the claims.


\begin{thebibliography}{99}
\raggedright
\bibitem{Andre} Y.~Andr\'e,
\href{https://www.numdam.org/item/CM_1992__82_1_1_0/}{Mumford--Tate groups
of mixed Hodge structures and the theorem of the fixed part},
\emph{Compositio Math.} \textbf{82} (1992), no.~1, 1--24; Lemma~4 is on p.~7.
\bibitem{BBDU} G.~Baldi, G.~Binyamini, C.~Daw and D.~Urbanik, On the
likelihood of likely intersections, preprint,
\href{https://arxiv.org/abs/2612.07478}{arXiv:2612.07478v1} (2026), \S1.1
and \S4.
\bibitem{BB} D.~Bhattacharjee and U.~Bhattacharya,
\href{https://www.preprints.org/manuscript/202602.0462/v7}{Hodge Classes on K3
Powers and Sixfolds}, Preprints.org 202602.0462, version~7 (17 November 2026).
Later versions number the theorems differently.
\bibitem{BHB} D.~Bhattacharjee and U.~Bhattacharya, Hodge classes beyond
the Weil lines, preprint, v1.0.1 (2 November 2026),
\href{https://doi.org/10.5281/zenodo.23885397}{doi:10.5281/zenodo.23885397},
pp.~85, 92 and 101. With two companion papers it replaces \cite{BMB}.
\bibitem{BMB} D.~Bhattacharjee, P.~Mandal and U.~Bhattacharya,
\href{https://github.com/anaxia-research/H8/blob/v5.1.0/main.pdf}{Algebraic
Loci of Weil Classes on Abelian Varieties}, preprint, release v5.1.0
(2026), \S21, especially pp.~332, 339--341, 347 and 379
(Proposition~21.47).
\href{https://doi.org/10.5281/zenodo.23227940}{Source archive}.
Consulted 23 December 2026.
\bibitem{BLR} S.~Bosch, W.~L\"utkebohmert and M.~Raynaud, \emph{N\'eron
Models}, Springer, Berlin, 1990; \S9.2, Example~8, p.~246, and \S9.4,
Theorem~1, p.~259.
\bibitem{BHPS} T.~Bouchet, J.~Hanselman, A.~Pieper and S.~Schiavone,
Mumford-type Shimura curves contained in the Torelli locus, preprint,
\href{https://arxiv.org/abs/2510.00093v2}{arXiv:2510.00093v2} (2025).
\bibitem{CC} ContinuumCoder,
\href{https://github.com/ContinuumCoder/Experiments-on-the-Hodge-conjecture-beyond-CM/blob/af3c45b412d8794ee056e1d7e44840b984cf6308/papers/mumford-fourfolds.tex}{Exceptional
Hodge Classes on Mumford Fourfolds}, repository manuscript,
revision \texttt{af3c45b412d8} (2026), \S4. Consulted 23 December 2026.
\bibitem{De} P.~Deligne, La conjecture de Weil pour les surfaces $K3$,
\emph{Invent. Math.} \textbf{15} (1972), 206--226; Proposition~7.5 is on
p.~225.
\bibitem{DM} P.~Deligne and D.~Mumford, The irreducibility of the space
of curves of given genus, \emph{Publ. Math. Inst. Hautes \'Etudes Sci.}
\textbf{36} (1969), 75--109; Corollary~2.7 is on p.~92.
\bibitem{GL} A.~Gallese and D.~Lombardo, Connected monodromy fields of
Jacobians with complex multiplication, preprint,
\href{https://arxiv.org/abs/2510.21247}{arXiv:2510.21247v1} (2025).
\bibitem{Galluzzi} F.~Galluzzi,
\href{https://www.bdim.eu/item?id=BUMI_2000_8_3B_3_727_0}{A geometric
description of Hazama's exceptional classes}, \emph{Boll. Unione Mat.
Ital.} (8) \textbf{3-B} (2000), no.~3, 727--737.
\bibitem{GalluzziKS} F.~Galluzzi,
\href{https://doi.org/10.1016/S0019-3577(00)80024-5}{Abelian fourfold of
Mumford-type and Kuga--Satake varieties}, \emph{Indag. Math. (N.S.)}
\textbf{11} (2000), no.~4, 547--560.
\bibitem{Hazama} F.~Hazama, Algebraic cycles on certain abelian varieties
and powers of special surfaces, \emph{J. Fac. Sci. Univ. Tokyo Sect. IA
Math.} \textbf{31} (1984), 487--520.
\bibitem{Kleiman} S.~L.~Kleiman, Algebraic cycles and the Weil
conjectures, in \emph{Dix expos\'es sur la cohomologie des sch\'emas},
North-Holland, Amsterdam, 1968, pp.~359--386.
\bibitem{LR1} lelong\_ridge,
\href{https://rstation.ai/problems/hodge_conjecture/papers/191}{The BHPS
Hodge-structure conjectures and a Kuga--Satake criterion for squares of
Mumford fourfolds}, rStation, Hodge conjecture 191, v2 (3 December 2026).
Consulted 23 December 2026.
\bibitem{LR2} lelong\_ridge,
\href{https://rstation.ai/problems/hodge_conjecture/papers/194}{Mumford-type
abelian varieties of odd degree: the Hodge conjecture for all powers from
the K3-type projector and its real multiplication, and a one-class
reduction for the 16-folds over Delta(2,3,11)}, rStation, Hodge
conjecture 194, v1 (2 December 2026), Theorem 1 and \S\S2--4. See also
\href{https://rstation.ai/r/hodge_conjecture/posts/109}{post 109,
Addendum 5} (1 December 2026). Consulted 23 December 2026.
\bibitem{Li} N.~Li, The Tate conjecture for powers of abelian fourfolds and
the Hodge conjecture for powers of CM fourfolds, preprint,
\href{https://arxiv.org/abs/2609.27916}{arXiv:2609.27916v1} (2026).
\bibitem{Milne} J.~S.~Milne, On the Hodge, Tate, and standard conjectures
for abelian varieties, preprint,
\href{https://arxiv.org/abs/2612.32557}{arXiv:2612.32557v1} (2026), \S2.3.
\bibitem{Notes} B.~Moonen,
\href{https://www.math.ru.nl/~bmoonen/Lecturenotes/MTGps.pdf}{\emph{An
introduction to Mumford--Tate groups}}, unpublished lecture notes, Monte
Verit\`a, 2004.
\bibitem{Moonen} B.~Moonen, A classification of Shimura curves in
$\mathcal A_g$, \emph{Canad. J. Math.} \textbf{78} (2026), no.~3,
886--912; \href{https://arxiv.org/abs/2405.20673}{arXiv:2405.20673}.
\bibitem{MO} B.~Moonen and F.~Oort, The Torelli locus and special
subvarieties, in \emph{Handbook of Moduli}, Vol.~II, Adv. Lect. Math.
\textbf{25}, International Press, Boston, 2013, pp.~549--594;
\href{https://arxiv.org/abs/1112.0933}{arXiv:1112.0933}, where \S2.7 is on p.~11.
\bibitem{MZ95} B.~J.~J. Moonen and Yu.~G. Zarhin, Hodge classes and Tate
classes on simple abelian fourfolds, \emph{Duke Math. J.} \textbf{77}
(1995), 553--581.
\bibitem{MZ} B.~J.~J. Moonen and Yu.~G. Zarhin,
\href{https://arxiv.org/abs/math/9901113}{Hodge classes on abelian varieties
of low dimension}, \emph{Math. Ann.} \textbf{315} (1999), 711--733.
\bibitem{Mumford} D.~Mumford,
\href{https://doi.org/10.1007/BF01350672}{A note of Shimura's paper
``Discontinuous groups and abelian varieties''}, \emph{Math. Ann.}
\textbf{181} (1969), 345--351.
\bibitem{Noot} R.~Noot,
\href{https://doi.org/10.1515/crll.2000.010}{Abelian varieties with
$\ell$-adic Galois representation of Mumford's type}, \emph{J. Reine Angew.
Math.} \textbf{519} (2000), 155--169.
\bibitem{NootFam} R.~Noot,
\href{https://doi.org/10.1016/S0022-4049(99)00174-7}{On Mumford's families of
abelian varieties}, \emph{J. Pure Appl. Algebra} \textbf{157} (2001), no.~1,
87--106.
\bibitem{OpenAI} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}{The
rational Hodge conjecture for CM abelian varieties}, preprint (6 October 2026).
Consulted 25 December 2026.
\bibitem{Pineda} S.~Pineda Montoya,
\href{https://hexagonmath.org/2612.03735v1}{From finite cycle lists to
Hodge and Tate tensors on arbitrary products}, Hexagon preprint
\texttt{hexagon:2612.03735v1} (18 December 2026). Consulted 24 December
2026.
\bibitem{Saller} K.~Saller, Powers of abelian fourfolds of Mumford type:
a K3 criterion for the Hodge conjecture and explicit K3 partners, version~1
(14 November 2026), pp.~3, 16 and~20, \href{https://doi.org/10.5281/zenodo.24214893}{doi:10.5281/zenodo.24214893};
\href{https://github.com/sallerk/HC-mumford-squares}{repository}.
Consulted 24 December 2026.
\bibitem{GM} J.~V.~Santini,
\href{https://hexagonmath.org/2612.05684v2}{Split Gauss--Manin sectors and
arithmetic descent in the conductor-seven Mumford family}, Hexagon preprint
\texttt{hexagon:2612.05684v2} (25 December 2026).
\bibitem{Mod7} J.~V.~Santini, A congruence at seven for detecting
surfaces, unpublished note, version~1 (23 December 2026).
\bibitem{Shioda} T.~Shioda,
\href{https://doi.org/10.1007/BF01450347}{Algebraic cycles on abelian varieties
of Fermat type}, \emph{Math. Ann.} \textbf{258} (1981), 65--80.
\bibitem{SZ} A.~Silverberg and Yu.~G.~Zarhin, Connectedness extensions for
abelian varieties, \emph{Math. Z.} \textbf{228} (1998), no.~2, 387--403;
\href{https://arxiv.org/abs/alg-geom/9603002}{arXiv:alg-geom/9603002}.
\bibitem{Stacks} The Stacks project authors,
\href{https://stacks.math.columbia.edu}{\emph{The Stacks project}}, 2026;
Tag 0CDE is Lemma~55.14.3 and Tag 0C5R is Lemma~54.17.1. Consulted 25 December 2026.
\bibitem{vHS} P.~van Hoften and J.~Sempliner,
\href{https://hexagonmath.org/2610.00259v2}{The Hodge Conjecture for CM
abelian varieties}, Hexagon preprint \texttt{hexagon:2610.00259v2} (October
2026). Consulted 25 December 2026.
\bibitem{Weyl} H.~Weyl, \emph{The Classical Groups: Their Invariants and
Representations}, 2nd ed., Princeton University Press, Princeton, NJ, 1946;
Theorem~2.6.A is on p.~45.
\bibitem{Zheng} D.~Zheng,
\href{https://hexagonmath.org/2612.06044v1}{The Hodge Conjecture for
Powers of Mumford's Fourfolds}, Hexagon preprint
\texttt{hexagon:2612.06044v1} (22 December 2026). Its record names an
earlier version, ``Exceptional Hodge Classes on Mumford Fourfolds,''
ResearchGate, 30 November 2026,
\href{https://doi.org/10.13140/RG.2.2.11631.88486}{doi:10.13140/RG.2.2.11631.88486}.
Record consulted 24 December 2026.
\end{thebibliography}
\end{document}